\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\pp}{\mathfrak p}
\newcommand{\qq}{\mathfrak q}
\newcommand{\NN}{\mathrm N}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\eps}{\varepsilon}
\newcommand{\SSS}{\mathfrak S}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\cond}{\operatorname{cond}}

\newcommand{\arx}[1]{arXiv~\texttt{#1}}
\title{Thirteen fourth powers of prime elements\\on number fields}
\author{Tianze Wang and Xiaodong Zhao}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Let $K$ be a fixed number field. We prove that a totally positive algebraic integer $n\in K$ of
sufficiently large absolute norm is a sum of thirteen fourth powers of totally positive prime
elements provided that the equation is soluble in units at every finite place of $K$. The proof uses
the Hardy--Littlewood method with diminishing ranges.
\end{abstract}

\makeatletter
\begingroup
\renewcommand{\@makefntext}[1]{\noindent#1}
\endgroup
\makeatother

\section{Introduction}\label{intro}

Zhao \cite{zZ} proved that every sufficiently large positive integer $n\equiv13\pmod{240}$ is a sum
of thirteen fourth powers of primes. We extend this result to an arbitrary number field and give
bounds for all conjugates of the prime elements. The only local obstructions occur at prime ideals
above $2$, $3$ and $5$.

Let $K$ be a fixed number field of degree $d$ and signature $(r_1,r_2)$, and let $\OO$ be its ring
of integers. Write $\nu(x)=|N_{K/\Q}(x)|$ for $x\in K$. For each archimedean place $v$ write $x_v$
for the corresponding conjugate of $x$, choosing one embedding from each complex conjugate pair. We
use the ordinary modulus at a complex place. A prime element of $\OO$ is a generator of a nonzero
prime ideal. We say that $x$ is totally positive if $x_v>0$ at every real place.

For $0\ne n\in\OO$ consider the local solubility condition
\begin{equation}\label{unit}
 \text{for every nonzero prime ideal }\pp,\qquad n=u_1^4+\cdots+u_{13}^4
       \quad\text{with }u_i\in\OO_\pp^\times ,
\end{equation}
where $\OO_\pp$ denotes the ring of integers of $K_\pp$.

\begin{theorem}\label{p:main}
Let $n\in\OO$ be totally positive and satisfy \eqref{unit}. If $\nu(n)$ is sufficiently large in
terms of $K$, then there exist totally positive prime elements $\pi_1,\ldots,\pi_{13}$ such that
\begin{equation}\label{p:goal}
    n=\sum_{i=1}^{13}\pi_i^4,\qquad
    |\pi_{i,v}|\le |n_v|^{1/4}\quad(1\le i\le13,\ v\mid\infty).
\end{equation}
The ideals $(\pi_i)$ may be chosen to have residue degree one and pairwise distinct absolute norms
greater than five. Let $R_K(n)$ count the ordered $13$-tuples of such ideals for which a choice of
totally positive generators satisfies \eqref{p:goal}. Then
\begin{equation}\label{many}
 R_K(n)\gg_K \frac{\nu(n)^{34691/28416}}{(\log\nu(n))^{13}} .
\end{equation}
\end{theorem}

At the real places the inequalities in \eqref{p:goal} follow from the equation. At a complex place
they restrict the size of the summands. Section~\ref{local} gives explicit congruence conditions
equivalent to \eqref{unit}. By Corollary~\ref{iff} these conditions are also necessary under the
restrictions on the prime ideals in Theorem~\ref{p:main}. The necessity of these conditions depends
on excluding prime elements dividing $30$.

Rieger \cite{rieger} and K\"orner \cite[S\"atze 7 and 8, pp.~221--222]{koerner} studied the
Waring--Goldbach problem over number fields. For fourth powers, K\"orner's asymptotic formula
applies to sums of $s\ge 17$ terms. See also Wang \cite{wang} for the general theory of Diophantine
equations over number fields. To treat thirteen terms we restrict ten of the prime elements
to diminishing ranges, a device used by Davenport \cite{zDav} for ordinary fourth powers.
This gives a weighted asymptotic formula in which the lengths of the ranges determine
the exponent in \eqref{many}.

Our choice of exponents follows Kawada and Wooley \cite[(4.5), (4.7) and Lemma~4.3]{zKW}, who trace
the corresponding mean value estimate over $\Z$ to Thanigasalam \cite[Theorem~3]{zTh89}. We prove
the requisite mean value estimates over $\OO$. Let $P$ denote the largest archimedean parameter and
put $M=P^d$. The exponents are
\begin{equation}\label{z:tuple}
 r=\frac{13}{16},\qquad
 (\lambda_1,\ldots,\lambda_6)
  =\left(1,r,r^2,\frac{91r^2}{111},\frac{78r^2}{111},\frac{78r^2}{111}\right).
\end{equation}
Three variables have $|\pi_v|\asymp P$ at every infinite place. For each $2\le j\le6$ we take two
variables with $|\pi_v|\asymp P^{\lambda_j}$ at every such place. Four variables share the shortest range. Put
\begin{equation}\label{p:budget}
 \Lambda=\sum_{i=1}^6\lambda_i=\frac{56003}{14208},\qquad
 4-\Lambda=\frac{829}{14208}<\frac1{16}.
\end{equation}
After normalising each prime sum by the volume of its range, we need a minor arc bound
of $o(M^{-4})$. The mean value estimate for six pairs of sums gives
$O_\eps(M^{-\Lambda+\eps})$. Hence a bound $M^{-\sigma}$ for the remaining long sum
suffices if $\sigma>4-\Lambda$. For larger values, Cauchy's inequality introduces a
quartic Weyl sum at the difference of two frequencies. Here Weyl's inequality requires
$2\sigma<1/8$. By \eqref{p:budget} the choice $\sigma=3/50$ meets both requirements.

We begin with four quartic Weyl sums over $\OO$ of respective volumes
$T^{111},T^{91},T^{78},T^{78}$. In Section~\ref{p:four} we combine a version of Hua's
inequality \cite{zHua} over $\OO$ with differencing in the longest range. Keeping the
resulting cubic sum in two of the three factors in H\"older's inequality gives
$O_\eps(T^{358-1/3+\eps})$ for the terms with unequal variables in that range,
compared with the diagonal bound $O_\eps(T^{358+\eps})$. In Section~\ref{z:outer}
we adjoin the two remaining pairs by completing sums modulo integral ideals.

Write $F_j$ for a normalised prime sum of range $P^{\lambda_j}$. The difficulty with
large values of $F_1$ is that the minor arc bound in Section~\ref{prime} saves only
powers of $\log M$. Even a loss of $M^\eps$ in estimating the shorter sums would be
too large. In Section~\ref{z:sample} we sum over the conductors of primitive additive
characters before integrating, uniformly in a common translate of the shorter sums.
For $u\ge M^{-\sigma}$ this gives the bound $O(M^{-4}(\log M)^C u^{-149/50})$
in \eqref{level} for the measure of $\{|F_1|\ge u\}$ with weight $|F_2\cdots F_6|^2$.
Where $|F_1|$ is maximal among the three long sums, their product is at most $(2u)^3$
in modulus on $u\le |F_1|<2u$. The remaining factor $u^{1/50}$ allows us to absorb
the logarithmic loss.

All thirteen sums contribute to the singular series. In the singular integral only the
three long sums retain their oscillation. After balancing $n$ by a unit we choose their
ranges to make this integral positive, with disjoint norm intervals for all thirteen
variables (Section~\ref{p:end}). Implied constants may depend on $K$ and the fixed weights.

\section{Additive characters and local solubility}\label{local}

We identify $K$ with its diagonal image in $V=K\otimes_\Q\R=\R^{r_1}\times\C^{r_2}$. For $x\in V$ put
\[
 d_v=[K_v:\R],\quad |x|_\infty=\max_v |x_v|,\quad
 \nu(x)=\prod_v |x_v|^{d_v},\qquad
 \Delta=2^{-r_2}|\operatorname{disc}K|^{1/2}.
\]
Lebesgue measure on $V$ assigns covolume $\Delta$ to $\OO$, with ordinary area measure on each
complex factor. Let $\Tr$ denote the trace on $V$, so that each complex place contributes twice the
real part of the corresponding coordinate. We write
\[
 \OO^\vee=\{y\in K:\Tr(y\OO)\subseteq\Z\},\quad
 \T=V/\OO^\vee,\quad e_\alpha(x)=\exp(2\pi i\Tr(\alpha x)).
\]
Thus $\OO^\vee$ is the inverse different of $K$. We integrate over $\T$ with Haar measure normalised
by $\int_\T\dd\alpha=1$. The orthogonality relation is
\[
          \int_\T e_\alpha(x)\dd\alpha=\one_{x=0}\qquad(x\in\OO).
\]
Unless a domain is indicated, all integrals in $\alpha$ are over $\T$. In real coordinates the trace
pairing has determinant of absolute value $2^{2r_2}$. Hence $\OO^\vee$ has covolume
$2^{-2r_2}/\Delta$, and the normalised measure on a fundamental domain is $2^{2r_2}\Delta$ times
Lebesgue measure. The factor $2^{2r_2}$ occurs also in Fourier inversion for the trace pairing.

For $b\in K$ the conductor of $e_b$ is the ideal $\cond e_b=\{x\in\OO:xb\in\OO^\vee\}$. An integral
ideal $\qq$ of norm $Q=\NN\qq$ gives rise to $Q$ additive characters modulo $\qq$, parametrised by
$\qq^{-1}\OO^\vee/\OO^\vee$. If $b,b'\in K$ are distinct and their characters have conductors of
norms $Q,Q'$, respectively, then
\begin{equation}\label{separate}
          \nu(b-b')\gg_K (QQ')^{-1}.
\end{equation}
Indeed, if the conductors are $\qq,\qq'$, then $b-b'\in(\qq\qq')^{-1}\OO^\vee$. The same estimate
holds for every nonzero representative of $b-b'$ modulo $\OO^\vee$.

\begin{lemma}\label{lem:kpack}
Let $\mathfrak a$ be a nonzero fractional ideal and let $\mathcal B$ be a product of intervals and
discs of radii $R_v>0$. Then for every $z\in V$ we have
\[
                    \#\bigl(\mathfrak a\cap(z+\mathcal B)\bigr)\ll_K 1+\nu(R)/\NN\mathfrak a.
\]
If $\mathcal B$ is centred at the origin, then $\#\{x\in\mathfrak a\cap\mathcal B:x\ne0\}\ll_K\nu(R)/\NN\mathfrak a$.
\end{lemma}
\begin{proof}
For distinct $x,y\in\mathfrak a$ we have $\nu(x-y)\ge\NN\mathfrak a$. On dividing the $v$th
coordinate by $R_v$, we obtain points separated in the maximum norm by at least $(\NN\mathfrak
a/\nu(R))^{1/d}$. Comparing volumes of disjoint balls of half this radius gives the first assertion.
A box centred at the origin can contain a nonzero element of $\mathfrak a$ only if
$\nu(R)\ge\NN\mathfrak a$.
\end{proof}

By Dirichlet's unit theorem every principal fractional ideal $\mathfrak a$ has a generator $a$ with
$|a_v|\asymp_K(\NN\mathfrak a)^{1/d}$ for all $v\mid\infty$. We call such a generator balanced.
Multiplying the ideals in each class by a fixed integral ideal in the inverse class and counting
balanced generators, we find that there are $O_K(Y)$ integral ideals of norm at most $Y$. Moreover,
in any dilate of a fixed compact subset of $V$ disjoint from the coordinate hyperplanes, the number
of generators of a given ideal is bounded uniformly in the dilation.

We shall use the following consequence of the divisor bound for ideals. If $0\ne t\in\OO$ and
$|t|_\infty\le Y^c$, then $t$ has $O_{\eps,c,K}(Y^\eps)$ divisors $h\in\OO$ with $|h|_\infty\le
Y^c$. Indeed, the number of ideal divisors of $(t)$ is $\ll_\delta\nu(t)^\delta$ for every
$\delta>0$. For each such ideal the logarithms of the absolute values of its admissible generators
lie in a box of side $O_{c,K}(\log Y)$, since $\nu(h)\ge1$. By the unit theorem this introduces at
most a power of $\log Y$. Taking $\delta$ sufficiently small proves the assertion. The same argument
applies to a fixed number of divisors and to any fixed finite extension of $K$.

\subsection{The singular series}
For an additive character $\chi$ of conductor $\qq$ put
\[
 \varphi(\qq)=|(\OO/\qq)^\times|,\quad
 S(\chi)=\frac1{\varphi(\qq)}\sum_{x\bmod\qq}^{*}\chi(x^4),\quad
 A_\qq(n)=\sum_{\cond\chi=\qq}S(\chi)^{13}\chi(-n).
\]
The asterisk denotes summation over reduced residue classes modulo $\qq$. We put $A_{\OO}(n)=1$.

\begin{proposition}\label{series}
The singular series $\SSS(n)=\sum_\qq A_\qq(n)$ satisfies
\[
 \sum_\qq Q |A_\qq(n)|\ll_K 1,\qquad
 \SSS(n)\asymp_K1\quad\text{if \eqref{unit} holds}.
\]
It vanishes if \eqref{unit} fails.
\end{proposition}
\begin{proof}
The Chinese remainder theorem shows that $A_\qq(n)$ is multiplicative in $\qq$. Put $q=\NN\pp$,
$s=v_\pp(4)$, and let $\varpi$ be a uniformizer at $\pp$. Suppose that $\chi$ is primitive modulo
$\pp^h$, where $h\ge2s+2$. In the sum defining $S(\chi)$ replace $x$ by $x+\varpi^{h-1-s}z$ and
average over $z\bmod\pp$. In the binomial expansion all terms of degree at least two in $z$ vanish
modulo $\pp^h$. Since $x$ is a unit, the linear term induces a nontrivial additive character modulo
$\pp$. Hence $S(\chi)=0$. For $\pp\nmid2$ the Weil bound \cite{zWeil} gives $S(\chi)\ll q^{-1/2}$
when $h=1$, whence $A_\pp(n)\ll q^{-11/2}$. The first estimate follows on forming the Euler product.

Let $N_h(n)$ denote the number of solutions of $\sum_{i=1}^{13}x_i^4\equiv n\bmod\pp^h$ in reduced
residue classes. By orthogonality, on grouping the additive characters according to their
conductors, we obtain
\[
       \sum_{j=0}^h A_{\pp^j}(n)
          =\frac{q^h N_h(n)}{\varphi(\pp^h)^{13}} .
\]
The left side is independent of $h$ for $h\ge2s+1$. Thus the local density is positive precisely
when the congruence is soluble in units to every power of $\pp$, or equivalently, by compactness,
when \eqref{unit} holds at $\pp$. For sufficiently large $q$ the local factor is $1+O(q^{-11/2})$.
Each of the finitely many remaining factors takes only finitely many values as $n$ varies, so its
positive values are bounded away from zero. This proves both assertions about $\SSS(n)$.
\end{proof}

\subsection{The local congruences}
Let $\bar n$ be the image of $n$ in $\F_q=\OO/\pp$. At the primes $\pp\nmid2$ the only conditions on $n$ are
\begin{equation}\label{odd}
 \bar n=\overline{13}\quad(q=3,5),\qquad
 \bar n\in\F_3\quad(q=9).
\end{equation}
To prove this, put $A=(\F_q^\times)^4$ and let $jA$ denote the sum of $j$ copies of $A$. For $q=3,5$
we have $A=\{1\}$. For $q=9$ we have $A=\{1,-1\}$ and $13A=\F_3$. If $q=7$ or $11$, then $A$
consists of the nonzero squares and $3A=\F_q$ by the Cauchy--Davenport theorem.

Suppose now that $q\ge13$. Since $|A|\ge(q-1)/4>\sqrt q-1$, no proper subfield contains $A$. The
linear span of $A$ over the prime field is itself a subfield and hence equals $\F_q$. The additive
stabilizer of $13A$ is invariant under multiplication by $A$. It follows that the stabilizer is
trivial whenever $13A\ne\F_q$. For $1\le j<13$, the identity $13A=jA+(13-j)A$ gives
$\operatorname{Stab}(jA)\subseteq\operatorname{Stab}(13A)$. Thus if $13A\ne\F_q$, all these
stabilizers are trivial. Applying Kneser's theorem \cite[Theorem~4.3]{zN} to $(j-1)A+A$ for
$2\le j\le13$ would give $|jA|\ge |(j-1)A|+|A|-1$ at each step, and hence
$|13A|\ge13(|A|-1)+1\ge q$, a contradiction. Finally, every solution in units modulo an odd prime
ideal lifts by Hensel's lemma, since $4x_1^3$ is a unit.

For $\pp\mid2$ put $e=v_\pp(2)$. It suffices to solve the congruence in units modulo $\pp^{3e+1}$.
Indeed, for $j>2e$ every element of $1+\pp^j$ has a square root in $1+\pp^{j-e}$ by Hensel's lemma.
Applying this twice gives $1+\pp^{3e+1}\subseteq(\OO_\pp^\times)^4$. If $E=n-\sum_i
u_i^4\in\pp^{3e+1}$, choose $w$ with $w^4=1+E/u_1^4$ and replace $u_1$ by $wu_1$.

\begin{corollary}\label{iff}
Let $n\in\OO$ be totally positive and of sufficiently large absolute norm. Then \eqref{unit} holds
if and only if $n$ admits a representation \eqref{p:goal} by totally positive prime elements whose
ideals have residue degree one and pairwise distinct absolute norms greater than five.
\end{corollary}
\begin{proof}
Theorem~\ref{p:main} gives sufficiency. Conversely, each $(\pi_i)$ has norm a rational prime greater
than five and is therefore coprime to $(30)$. Thus the $\pi_i$ give a solution in units at every
$\pp\mid(30)$. At all other primes local solubility in units follows from the preceding argument.
\end{proof}

For $K=\Q$ the local conditions reduce to $n\equiv13\pmod{240}$. Every rational integer in this
progression satisfies \eqref{unit} over every number field, by extension of scalars at each finite
place. For $K=\Q(i)$ and $n=a+bi$ the conditions are
\begin{equation}\label{gauss}
       a\equiv13\bmod5,\quad b\equiv0\bmod15,\quad
       a+bi\equiv13\bmod(1+i)^7 .
\end{equation}
Indeed, $5$ splits and $3$ is inert in $\Z[i]$. For $\varpi=1+i$ the four roots of unity form a
reduced residue system modulo $\varpi^3$, and the binomial theorem gives $(1+\varpi^3
u)^4\equiv1\pmod{\varpi^7}$.

The dyadic condition depends on the completion. For example, in $\Q(\sqrt{-11})$ the completion at
$2$ is the unramified quadratic extension of $\Q_2$. Write each unit as a Teichm\"uller
representative times $1+2u$. Its fourth power is congruent modulo $8$ to one of $1,\zeta,\zeta^2$,
where $\zeta$ is a primitive cube root of unity. A sum of thirteen such powers cannot vanish modulo
$8$. Indeed, since $1,\zeta$ form a local integral basis and $\zeta^2=-1-\zeta$, the three
multiplicities would be congruent modulo $8$. Their sum is $13$, so each would be congruent to $7$
modulo $8$, which is impossible.

\section{A mean value estimate for quartic Weyl sums in diminishing ranges}\label{p:four}

We first work with unnormalised sums. By a box $\mathcal B\subset V$ we mean a product of compact
intervals in $\R_{>0}$ and closed discs in $\C^\times$, one for each infinite place. We take each
factor $\mathcal B_v$ sufficiently small that, on a slightly larger interval or disc,
\[
     |z^j-w^j|\asymp |z-w|\qquad (j=2,3,4).
\]
At a complex place we also require that, for each $j=1,2,4$, the values of $z^j$ on the enlarged
disc lie in an open half-plane bounded away from zero. Such boxes exist about every point of $V$
with positive real coordinates and nonzero complex coordinates. By a smooth weight on $\mathcal B$
we mean a nonnegative smooth function supported in $\mathcal B$ which factors over the infinite
places.

Let $T$ be large. We take all volume parameters to be fixed powers of $T$ and write $A\lesssim B$ if
$A\ll_\eps T^\eps B$ for every $\eps>0$. The implied constants may depend on the boxes and the
exponents. Consider the quartic Weyl sum
\[
 A_X(\alpha)=\sum_{x\in\OO} w_X(x)e_\alpha(x^4)
\]
with $0\le w_X(x)\ll1$ supported on $X^{1/d}\mathcal B$. By orthogonality, a mean value that counts
solutions with nonnegative weights is bounded, up to a constant, by the corresponding number of
solutions in the full boxes.

\subsection{Mean values of the first difference}
Put $f(x)=x^4$ and $\Delta_h f(x)=f(x+h)-f(x)$. For $1\le H\le X$ define
\[
 D_h=\sum_x w_X(x+h)w_X(x)e_\alpha(\Delta_h f(x)),\qquad
 G_{X,H}=\sum_{0<|h|_\infty\le C H^{1/d}}D_h,
\]
where $C$ is a sufficiently large constant to be specified below. Unless otherwise indicated,
sums over $h$ in this subsection are restricted to $0<|h|_\infty\le C H^{1/d}$. Fix $C_0>0$
and let $W$ be a nonnegative trigonometric polynomial whose frequencies $t\in\OO$ satisfy
$|t|_\infty\le C_0 U^{4/d}$. If $H=U^4/X^3$ lies in $[1,X]$ and $C$ is sufficiently large
in terms of $C_0$ and the box for $A_X$, then
\begin{equation}\label{p:short}
 \int |A_X|^2 W=\left(\sum_x w_X(x)^2\right)\int W+\int G_{X,H} W .
\end{equation}
Indeed, by orthogonality a pair $x,x+h$ can contribute only if
$|(x+h)^4-x^4|_\infty\le C_0 U^{4/d}$. By the choice of the box for $A_X$, there is a
constant $c>0$ such that on the support of the weights
\[
       cX^{3/d}|h_v|\le |(x_v+h_v)^4-x_v^4|\le C_0 U^{4/d}
       \qquad(v\mid\infty)
\]
for every contributing pair. Hence $|h|_\infty\le (C_0/c)H^{1/d}$. Taking $C\ge C_0/c$
and separating the terms with $h=0$ proves \eqref{p:short}.

\begin{lemma}\label{p:fixed}
Let $B=A_U$ be a quartic Weyl sum as above. Then
\begin{align}
 \int \sum_h |D_h|^2 |B|^4
   &\lesssim HX U^2+(HX)^{1/2}U^3,\label{p:mixed}\\
 \int |G_{X,H}|^2 |B|^4
   &\lesssim H\{HX U^2+(HX)^{1/2}U^3\},\label{p:mixed2}\\
 \int |G_{X,H}|^4&\lesssim H^3 X^2.\label{p:g4}
\end{align}
The first two estimates hold for arbitrary $U$, independently of the choice of $H$.
\end{lemma}
\begin{proof}
We begin with two applications of the divisor bound. For $1\le j\le3$ and $0\ne m\in\OO$ the equation
\[
          \Delta_{h_j}\cdots\Delta_{h_1}f(x)=m
\]
has $O_\eps(T^\eps)$ solutions in the prescribed ranges. Indeed, every $h_i$ divides $m$ in $\OO$.
For fixed shifts the polynomial on the left has degree $4-j$ in $x$.

We shall also need to exclude $m=0$ when all shifts are nonzero and all $2^j$ arguments lie in the
same box. For $j=1$ this follows from the choice of box. For $j=2,3$ we have, at each embedding,
\[
 \frac{\Delta_{h_j}\cdots\Delta_{h_1}f(x)}{h_1\cdots h_j}
  =\int_{[0,1]^j} f^{(j)}(x+t_1h_1+\cdots+t_jh_j)\dd t_1\cdots\dd t_j.
\]
The argument of the derivative remains in the box by convexity. The functions $f''(z)=12z^2$ and
$f'''(z)=24z$ are positive on the real intervals, and their values on each complex disc lie in open
half-planes bounded away from zero. The integral therefore cannot vanish.

Next, every Fourier coefficient of $B^2$ is $O_\eps(T^\eps)$. For $z,w$ in the box of summation,
$z^4+w^4\ne0$ by the half-plane condition at complex places and positivity at real places. In $K(i)$
we have
\[
             z^4+w^4=(z^2+iw^2)(z^2-iw^2).
\]
The absolute values of the conjugates of both factors are bounded by a fixed power of $T$. The
divisor bound in $K(i)$ therefore gives $O_\eps(T^\eps)$ possibilities for the factors when the sum
is prescribed. They determine $z^2$ and $w^2$. Since there are $O(U^2)$ pairs, orthogonality gives
\begin{equation}\label{p:4}
                  \int |B|^4\lesssim U^2 .
\end{equation}

Let $\mathcal T$ be the set of frequencies occurring in $B^2$, and put $b=|\mathcal T|\ll U^2$. For
$j=2,3$ denote by $S_j$ the number of solutions of
\[
  \Delta_{h_j}\cdots\Delta_{h_1}f(x)=t'-t,\qquad
  t,t'\in\mathcal T,\qquad 0<|h_1|_\infty\le C H^{1/d},
\]
in which the shifts are nonzero and all $2^j$ arguments of $f$ belong to the box of summation for
$A_X$. Expand $|D_h|^2$ in \eqref{p:mixed}, writing $x,x'$ for the two variables. The diagonal
$x=x'$ contributes $\ll HX\int |B|^4$. For $x\ne x'$ put $h_2=x'-x$ and $h_1=h$. By the bound for
the coefficients of $B^2$, the remaining contribution is $\ll_\eps T^\eps S_2$.

For fixed $h,k,t$ write $Q_{h,k}(x)=\Delta_k\Delta_h f(x)$ and let
\[
 r(h,k,t)=\#\{(x,u):u\in\mathcal T,\ Q_{h,k}(x)=u-t\},
\]
subject to the same restrictions on the shifts and arguments. Then $S_2=\sum_{h,k,t}r(h,k,t)$. Since
$|k|_\infty\ll X^{1/d}$, at most $O(HXb)$ triples occur. We claim that Cauchy's inequality gives
\begin{equation}\label{p:cs}
              S_2^2\ll HX b(S_2+S_3).
\end{equation}
To estimate $\sum r(h,k,t)^2$, consider two solutions $(x,u)$ and $(x',u')$ for the same $h,k,t$.
The diagonal $x=x'$ forces $u=u'$ and contributes $S_2$. Otherwise put $\ell=x'-x$. We have
\[
        \Delta_\ell Q_{h,k}(x)=u'-u,\qquad t=u-Q_{h,k}(x).
\]
The first equation gives a solution counted by $S_3$, since the eight arguments of $f$ lie in the
original box. The second determines $t$ uniquely, and $x'=x+\ell$. Thus each solution counted by
$S_3$ occurs at most once in the off-diagonal sum. This proves \eqref{p:cs}. By the divisor bound
for third differences, $S_3\lesssim b^2$. Hence
\[
       S_2\lesssim HX b+(HX)^{1/2}b^{3/2}.
\]
Together with \eqref{p:4} this proves \eqref{p:mixed}. Applying Cauchy's inequality to the sum over
$h$ gives \eqref{p:mixed2}.

For \eqref{p:g4} we adapt an argument of Wooley \cite[Lemma~3.2]{zWo}. The divisor bound for first
differences gives $\int |G_{X,H}|^2\lesssim HX$. By Cauchy's inequality it suffices to estimate
\[
      H\int \sum_h |D_h|^2 |G_{X,H}|^2 .
\]
The diagonal in $|D_h|^2$ contributes $\ll H^2X\int |G_{X,H}|^2\lesssim H^3X^2$. Off the diagonal we
first choose the two terms in $|G_{X,H}|^2$, in $O((HX)^2)$ ways. The difference of their
frequencies determines a nonzero second difference up to sign. By the divisor bound there are
$O_\eps(T^\eps)$ choices for the two shifts and $x$. Multiplying by $H$ gives \eqref{p:g4}.
\end{proof}

\subsection{Hua's inequality for quartic sums}
For any $B=A_U$ one has
\begin{equation}\label{p:hua}
              \int |B|^8\lesssim U^5,\qquad
              \int |B|^6\lesssim U^{7/2}.
\end{equation}
Expand $|B|^2$ according to the difference of the two variables and apply Cauchy's inequality to the
sum over the $O(U)$ possible shifts. Expanding each resulting square introduces a second shift. The
terms for which either shift vanishes contribute $O(U^2)$ before multiplication by the Cauchy factor
$O(U)$. We obtain
\[
     |B|^4\ll U^3+U|\mathcal Q(\alpha)|,\qquad
     \int |\mathcal Q|^2\lesssim U^3,
\]
where $\mathcal Q$ is the sum over the two nonzero shifts and the original variable. There are
$O(U^3)$ such triples. The second estimate follows by orthogonality and the divisor bound for second
differences. Multiplying the first inequality by $|B|^4$, integrating and applying \eqref{p:4} and
Cauchy's inequality, we find that $I=\int|B|^8$ satisfies
\[
                    I\lesssim U^5+U^{5/2} I^{1/2}.
\]
This gives the eighth moment in \eqref{p:hua}. The sixth moment follows by interpolation with \eqref{p:4}.

\subsection{The mixed eighth moment}
\begin{theorem}\label{p:fourpair}
Let $X=T^{111}$, $U=T^{91}$ and $V_1=T^{78}$, and write
\[
          A=A_X,\qquad B=A_U,\qquad C_i=A_{V_1}\quad (i=1,2).
\]
The sums $C_1,C_2$ may have different weights and boxes of summation. Then
\begin{equation}\label{p:target}
                  \int |ABC_1 C_2|^2\lesssim T^{358}.
\end{equation}
\end{theorem}
\begin{proof}
By Cauchy's inequality the left side of \eqref{p:target} is at most the geometric mean of the
integrals $\int |AB|^2|C_i|^4$ for $i=1,2$. We may therefore suppose that $C_1=C_2=C$.

We first estimate the two mixed moments of $B$ and $C$ needed below. In applying \eqref{p:short} to
$|B|^2$ with weight $|C|^4$ or $|C|^6$, we take $H_0=V_1^4/U^3=T^{39}$. Denote the corresponding
differenced sum by $J=G_{U,H_0}$ and its summands by $D_h^B$. By \eqref{p:mixed},
\[
 \int\sum_h |D_h^B|^2 |C|^4
 \lesssim T^{39+91+156}+T^{(39+91)/2+234}
 \lesssim T^{299}.
\]
Cauchy's inequality in $h$ gives $\int |J|^2|C|^4\lesssim T^{338}$. Applying Cauchy's inequality to
the off-diagonal term in \eqref{p:short} and using \eqref{p:4}, we obtain
\begin{equation}\label{p:b4}
 \int |B|^2 |C|^4
 \lesssim T^{91+156}+T^{(338+156)/2}\lesssim T^{247}.
\end{equation}
For the sixth power of $C$ we apply Cauchy's inequality to $|J||C|^2$ and $|C|^4$. By \eqref{p:hua},
\begin{equation}\label{p:b6}
 \int |B|^2 |C|^6
 \lesssim T^{91+273}+T^{(338+390)/2}\lesssim T^{364}.
\end{equation}

We now difference the longest sum $A$, taking $H=U^4/X^3=T^{31}$ and $G=G_{X,H}$. Equations
\eqref{p:mixed2} and \eqref{p:g4} give
\begin{align}
 \int |G|^2 |B|^4
 &\lesssim T^{31}\left(T^{142+182}+T^{71+273}\right)
 \lesssim T^{375},\label{p:gb}\\
 \int |G|^4 &\lesssim T^{3\cdot31+2\cdot111}=T^{315}.\label{p:gg}
\end{align}
By \eqref{p:b4} the diagonal contribution in \eqref{p:short} is $\lesssim T^{111+247}$. To estimate
the off-diagonal contribution we use the factorisation
\begin{equation}\label{p:factor}
 |G|\,|B|^2 |C|^4
  =(|B|^2 |C|^6)^{2/3}
   (|G|^2 |B|^4)^{1/6}(|G|^4)^{1/6}
\end{equation}
H\"older's inequality with exponents $3/2,6,6$ and the estimates \eqref{p:b6}--\eqref{p:gg} now yield
\begin{equation}\label{p:key}
 \int |G|\,|B|^2 |C|^4
   \lesssim T^{(4\cdot364+375+315)/6}
    =T^{1073/3}.
\end{equation}
The exponent $1073/3=358-1/3$ saves a factor $T^{1/3}$ over the diagonal bound, apart from $T^\eps$.
The same estimate holds with $|C_1C_2|^2$ in place of $|C|^4$ by Cauchy's inequality with weight
$|G|\,|B|^2$. This completes the proof.
\end{proof}

\begin{remark}
Keep $U=T^{91}$ and $V_1=T^{78}$, and take $X=T^x$ with $110\le x\le112$. Then $H=T^{364-3x}$, and
the exponents in \eqref{p:gb} and \eqref{p:gg} are $819-4x$ and $1092-7x$, respectively. The
off-diagonal estimate is at most the diagonal bound precisely when
\[
             (3367-11x)/6\le x+247
              \quad\Longleftrightarrow\quad x\ge1885/17 .
\]
The endpoint gives $91/x=119/145$. We use $91/111$ in \eqref{z:tuple} to retain the power saving in \eqref{p:key}.

\end{remark}

\section{Mean values for five and six pairs of variables}\label{z:outer}

We now take smooth weights and normalise the Weyl sums by the volumes of their ranges. With $M=P^d$
and $\lambda_i$ as in \eqref{z:tuple}, put
\[
    f_i^\circ(\alpha)=M^{-\lambda_i}
       \sum_{x\in\OO} W_i(x/P^{\lambda_i})e_\alpha(x^4),
\]
where the $W_i$ are fixed smooth weights as in Section~\ref{p:four}. We allow distinct weights even
when the exponents coincide.

\begin{proposition}\label{six}
For $j=1,2,3$ one has
\begin{equation}\label{z:tail}
      \int_\T\prod_{i=j}^6|f_i^\circ(\alpha)|^2\dd\alpha
      \ll_\eps M^{-\sum_{i=j}^6\lambda_i+\eps}.
\end{equation}
\end{proposition}

For $j=3$ this is Theorem~\ref{p:fourpair} with $T=M^{r^2/111}$, after division by $T^{716}$. We
deduce the cases $j=2$ and $j=1$ successively. At either stage let $R$ be the archimedean parameter
of the longest sum and put $N=R^d$. The two longest ranges then have volumes of order $N$ and $N^r$.
Write $a=4r-3=1/4$ and use the notation
\[
     f_\lambda(\alpha)=N^{-\lambda}\sum_{x\in\OO}
                  W_\lambda(x/R^\lambda)e_\alpha(x^4).
\]
The weight may vary from one sum to another. We shall difference the longest sum and estimate the
resulting cubic sum by Weyl's inequality or by completion, according to the quality of approximation
to $\alpha$ by elements of $K$.

\subsection{Weyl's inequality with an ideal denominator}
For $T>0$ and $\alpha,\beta\in V$ put
\[
 D_T(\beta)=\prod_{v\mid\infty}\max(1,T|\beta_v|)^{d_v},
 \qquad B_T(\alpha)=\inf_{b\in K}(\NN\cond e_b)D_T(\alpha-b).
\]
The infimum is over all $b\in K$ and is unchanged on translating $\alpha$ by $\OO^\vee$. It is
attained, since a bound on the product restricts $b$ to a bounded set and its conductor to finitely
many ideals. Put $H=N^a$ and
\[
 G(\alpha)=\sum_{0<|h|_\infty\le C R^a}
 \sum_{x\in\OO} W_1((x+h)/R)W_1(x/R)e_\alpha((x+h)^4-x^4).
\]
\begin{lemma}\label{lem:ksharpweyl}
Uniformly for $\alpha\in V$ we have
\begin{align*}
 |G/(NH)|^4&\ll_\eps N^\eps(N^{-1}+ B_{R^{3+a}}(\alpha)^{-1}),\\
 |f_1|^8&\ll_\eps N^\eps(N^{-1}+ B_{R^4}(\alpha)^{-1}).
\end{align*}
\end{lemma}
\begin{proof}
For $G$ we apply H\"older's inequality to the sum over $h$ and Weyl differencing twice to the cubic
sum in $x$ for fixed $h$. For $f_1$ we apply Weyl differencing three times. At each step we square,
apply Cauchy's inequality in the preceding shifts and group the pairs of variables according to
their difference. Each new shift ranges over a box of volume $O(N)$ and carries a factor $N^{-1}$
from the normalisation. The linear phase at the last step is $e_{24\alpha y}(x)$ up to a constant of
modulus one, where $y$ is the product of the three shifts. For $G$ one of these shifts is $h$, which
is nonzero and ranges over a box of volume $O(H)$.

The contribution from $y=0$ is $O(N^{-1})$. For $y\ne0$ the divisor bound of Section~\ref{local}
gives $O_\eps(N^\eps)$ factorisations in the prescribed ranges. On rescaling $x$ by $R$, all
derivatives of the resulting weights are bounded uniformly in the shifts.

Put $b_0=2+a$ for $G$ and $b_0=3$ for $f_1$. By Poisson summation the normalised linear sum is bounded by
$C_J\sum_{c\in\OO^\vee}(1+R|24\alpha y-c|_\infty)^{-J}$.
It thus suffices to count the pairs $(y,c)\in\OO\times\OO^\vee$ satisfying
\[
 0<|y|_\infty\ll R^{b_0},\quad |24\alpha y-c|_\infty\le Z/R
\]
for dyadic $Z\ge1$, divide the count by $N^{b_0}$ and sum with weights $O_J(Z^{-J})$.

Suppose first that two such pairs are linearly independent over $K$. Multiplying each by the
elements of a fixed integral basis gives a $\Q$-basis of $K^2$. Under the change of variables
\[
            (y,c)\longmapsto (R^{-b_0}y,R(24\alpha y-c)/Z)
\]
these $2d$ vectors remain linearly independent over $\R$ and have bounded length. Let $\Gamma$ be
the image of $\OO\times\OO^\vee$ under this change of variables and $\Gamma_0$ the sublattice
generated by the $2d$ vectors. The fundamental parallelepiped of $\Gamma_0$ has bounded diameter. In
each coset of $\Gamma_0$ in $\Gamma$, the translates of this parallelepiped by the points under
consideration have disjoint interiors and lie in a fixed bounded box. Comparing volumes and summing
over the cosets, we obtain
\[
       \ll_K\frac{[\Gamma:\Gamma_0]}{\operatorname{covol}(\Gamma_0)}
         =\frac{1}{\operatorname{covol}(\Gamma)}
         \ll_K N^{b_0-1}Z^d
\]
points, where the last bound follows from the determinant of the change of variables.

If no two pairs are independent over $K$ and the set is nonempty, then $c=24by$ for some fixed $b\in
K$. Hence $24y\in\cond e_b$. Write $Q=\NN\cond e_b$. At each infinite place we have
\[
 |y_v|\ll R^{b_0} Z/\max(1,R^{b_0+1}|\alpha_v-b_v|).
\]
By the second part of Lemma~\ref{lem:kpack}, the number of nonzero $24y$ is
\[
      \ll_K \frac{N^{b_0}Z^d}{Q D_{R^{b_0+1}}(\alpha-b)} .
\]
On dividing by $N^{b_0}$, the two cases give bounds $O_K(Z^d/N)$ and
$O_K(Z^d/B_{R^{b_0+1}}(\alpha))$, respectively. Summation over $Z$ completes the proof.
\end{proof}

\subsection{Complete exponential sums modulo prime ideal powers}

We require a bound uniform in the modulus, including powers of primes above $2$ and $3$. We
normalise the valuation by $v_\pp(\varpi)=1$.

\begin{lemma}\label{poly}
Let $k\in\{3,4\}$ and let $f\in\OO_\pp[t]$ have degree at most $k$. Suppose that some nonconstant
coefficient of $f$ is a unit. If $\chi$ is a primitive additive character modulo $\pp^h$, then
\[
      \left|q^{-h}\sum_{x\bmod\pp^h}\chi(f(x))\right|
                   \ll_K q^{-h/k},\qquad q=\NN\pp.
\]
\end{lemma}
\begin{proof}
Suppose first that the residue characteristic exceeds $k$ and $q\ge(k-1)^k$. We argue by induction
on $h$. For $h=1$ we use the Weil bound \cite{zWeil}. For $h\ge2$ replace $x$ by $x+\varpi^{h-1}z$
and sum over $z\bmod\pp$. Only the classes $c\bmod\pp$ with $f'(c)\equiv0\bmod\pp$ contribute. If
$c$ is a root of multiplicity $m$ of the reduction of $f'$, write
\[
       f(c+\varpi y)=f(c)+\varpi^b g(y)
\]
where $g$ has a unit nonconstant coefficient. The coefficient of $y^{m+1}$ shows that $b\le m+1\le
k$. By induction the contribution of this class is at most $Cq^{-1-(h-b)_+/k}$, where
$x_+=\max(x,0)$ and we use the trivial estimate if $b\ge h$. If $b=k$, then $m=k-1$ and there is
only one contributing class. Otherwise each class contributes at most $Cq^{-h/k}q^{-1/k}$ and
$(k-1)q^{-1/k}\le1$.

For each of the finitely many remaining primes, choose an integer $c_0>v_\pp(k!)+2$ and put
$B=\lfloor h/k\rfloor$. By enlarging the implied constant we may assume that $B>2c_0$. Extend
$v_\pp$ to a splitting field of $f'$. We first set aside the residue classes $c\bmod\pp^B$ for which
$v_\pp(c-\beta)\ge B-c_0$ for some root $\beta$ of $f'$. For each $\beta$ all such classes lie in a
single residue class modulo $\pp^{B-c_0}$, if any exist. Their total contribution is
$O_k(q^{-B+c_0})$.

In any other residue class write $f'(t)=a_0\prod_i(t-\beta_i)$. By multiplicativity of the Gauss norm,
\[
 v_\pp(a_0)+\sum_i\min(0,v_\pp(\beta_i))\le v_\pp(k!),
\]
since the left side is the minimum valuation of the coefficients of $f'$ and some nonconstant
coefficient of $f$ is a unit. It follows that $a'=v_\pp(f'(c))\le v_\pp(k!)+(k-1)(B-c_0)$, whence
$B+a'<h$. In the polynomial
\[
        \frac{f(c+\varpi^B y)-f(c)}{\varpi^{B+a'}}
\]
the linear coefficient is a unit. For $j\ge2$ the coefficient of $y^j$ has valuation at least
$(j-1)c_0-v_\pp(j)>0$. This follows by expanding the derivative $\prod_i(1+\varpi^B y/(c-\beta_i))$
and integrating term by term. Successive lifting shows that the polynomial permutes the residue
classes modulo every power of $\pp$. The induced character modulo $\pp^{h-B-a'}$ is nontrivial, so
the sum over this class vanishes. The classes set aside above contribute $O_K(q^{-h/k})$, as
required.
\end{proof}

\subsection{Completion of the Weyl sums and a mean square over characters}
Define multiplicative functions $b_3,b_4,c$ on integral ideals by the following table. An entry
$\gamma$ in the column for $e$ denotes the value $q^{-\gamma}$ at $\pp^e$, where $q=\NN\pp$.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}ccccc@{}}
\hline
 & $e=1$ & $e=2$ & $e=3$ & $e\ge4$\\
\hline
$b_3$ & $1/2$ & $2/3$ & $1$ & $e/3$\\
$b_4$ & $1/2$ & $1$ & $1$ & $e/4$\\
$c$ & $1$ & $2$ & $2$ & $\min(2\lceil e/4\rceil,e-2\lfloor(e-1)/4\rfloor)$\\
\hline
\end{tabular}
\end{center}
Write $\alpha=b+\beta$ with $b\in K$ and $\beta\in V$, and put $\qq=\cond e_b$, $Q=\NN\qq$ and
$D=D_{R^{3+a}}(\beta)$. Fix $\theta_0<1$ sufficiently close to one.

\begin{lemma}\label{lem:kthree}
For $QD\le N^{\theta_0}$ one has
\begin{align}
 |G|&\ll_\eps NH N^\eps b_3(\qq) D^{-1},\label{eq:kG}\\
 |f_r|&\ll_\eps N^\eps b_4(\qq)D^{-1/2}(1+QD/N^r).\label{eq:kr}
\end{align}
For any fixed $0<\lambda\le1$ and every $\beta$,
\begin{equation}\label{eq:kclass2}
 \sum_{\chi\bmod\qq}|f_\lambda(\chi+\beta)|^2
 \ll_\eps N^\eps Q\big(N^{-\lambda}+c(\qq)\big)
 \qquad(Q\le N).
\end{equation}
Here the sum runs over all additive characters modulo $\qq$. If $\chi=e_c$, we write
$f_\lambda(\chi+\beta)$ for $f_\lambda(c+\beta)$, which is independent of the representative $c$
modulo $\OO^\vee$.
\end{lemma}
\begin{proof}
For $F\in\OO[x]$ split the sum $L_0^{-d}\sum_{x\in\OO} W(x/L_0)e_\alpha(F(x))$ into residue classes
modulo $\qq$. Poisson summation in each class gives
\[
 \Delta^{-1}\sum_{\eta\in\qq^{-1}\OO^\vee}
 \left(Q^{-1}\sum_{z\bmod\qq}e_b(F(z))e_\eta(z)\right)
 \int_V W(u)e_\beta(F(L_0u))e_{-L_0\eta}(u)\dd u ,
\]
where $\dd u$ is Lebesgue measure and the covolume of $\qq$ is $Q\Delta$. For the inner sum in $G$
take $L_0=R$, $F(x)=(x+h)^4-x^4$ and $W(u)=W_1(u+h/R)W_1(u)$. For $f_r$ take $L_0=R^r$ and
$F(x)=x^4$. In both cases the derivatives of positive order $j$ of the phase arising from $\beta$ at
$v$ are $O_j(D_v)$, where $D_v=\max(1,R^{3+a}|\beta_v|)$, since $4r=3+a$.

If $L_0|\eta_v|>C_1D_v$ for a sufficiently large constant $C_1$, repeated integration by parts gives
a bound $\ll_J(L_0|\eta_v|)^{-J}$ for every $J>0$ at that place. In the box $L_0|\eta_v|\le C_1D_v$
for all $v$, Lemma~\ref{lem:kpack} gives $O(1+QD/L_0^d)$ frequencies, since
$\NN(\qq^{-1}\OO^\vee)=1/(Q|\operatorname{disc}K|)$. Enlarging the sides by dyadic factors $Z_v\ge1$
multiplies this bound by at most $\prod_v Z_v^{d_v}$. For $G$, the presence of a nonzero frequency
in the enlarged box implies $\prod_v Z_v^{d_v}\gg N/(QD)\ge N^{1-\theta_0}$. Summing over the $Z_v$,
we find that all the nonzero frequencies together contribute $O_J(N^{-J})$ for every fixed $J$.

The Chinese remainder theorem factors the complete sum into sums modulo prime ideal powers. Since
$\qq$ is the conductor of $e_b$, the characters $x\mapsto e_b(tx)$, with $t$ running through the
residue classes modulo $\qq$, exhaust the additive characters modulo $\qq$. Thus the factor
$e_\eta(z)$ adds a linear term to the polynomial in each local sum.

For $\eta=0$ we have
\[
 \left|Q^{-1}\sum_{z\bmod\qq}e_b((z+h)^4-z^4)\right|
 \ll_\eps N^\eps b_3(\qq)\NN((h)+\qq)^{1/2}.
\]
Indeed, for $\pp^e\Vert\qq$ cancel $t=\min(v_\pp(h),e)$ powers of $\pp$ from the polynomial and the
modulus. If $t<e$, the resulting leading coefficient is a unit at odd primes. At dyadic primes any
further common power of $\pp$ dividing the coefficients has exponent at most $v_\pp(4)$. Apply
Lemma~\ref{poly} and, for a remaining modulus $\pp$, the Weil bound \cite{zWeil} outside the
finitely many primes of small residue characteristic. The table gives $b_3(\pp^{e-t})\le
q^{t/2}b_3(\pp^e)$. The product of the local constants is $O_\eps(N^\eps)$ by the divisor bound.

At $v$ the derivative of $(Ru_v+h_v)^4-(Ru_v)^4$ with respect to $u_v$ has absolute value $\asymp
R^3|h_v|$ on the support. Repeated integration by parts bounds the integral for $\eta=0$ by
\[
             \ll_J \prod_v(1+R^3|\beta_v h_v|)^{-J}.
\]
To sum over $h$, use
\[
       \NN((h)+\qq)^{1/2}
          \le\sum_{\substack{\mathfrak b\mid\qq\\h\in\mathfrak b}}
                    (\NN\mathfrak b)^{1/2}.
\]
For each $\mathfrak b\mid\qq$, Lemma~\ref{lem:kpack} bounds the number of nonzero $h\in\mathfrak b$
with $|h_v|\ll R^a Z_v/D_v$ at every place by
\[
          \ll_K \frac{H\prod_v Z_v^{d_v}}{D\NN\mathfrak b}.
\]
Summing over the dyadic $Z_v$ and using $\sum_{\mathfrak b\mid\qq}(\NN\mathfrak b)^{-1/2}\ll_\eps
N^\eps$ proves \eqref{eq:kG}.

The local polynomial now has the form $x^4+tx$. For $\pp\nmid 2$ and $e=2,3$, summing over the last residue digit leaves at most three classes modulo $\pp$, the roots of $4x^3+t$. This gives $O(q^{-1})$ for the normalised sum. For $e=1$ use the Weil bound, and for $e\ge4$ use Lemma~\ref{poly}. Enlarging the constants at the finitely many exceptional primes for $e\le3$, we obtain a bound $\ll_\eps N^\eps b_4(\qq)$ for the normalised complete sum.

We next bound the integral by $O(D^{-1/2})$ uniformly in $\eta$. At a place with $D_v>1$ take the
square of the absolute value of the local integral and write $z$ for the difference of the two
variables. The linear term then contributes a phase depending only on $z$. The gradient of the
remaining phase in the original variable $u$ has length $\gg D_v|z|$, since $|(u+z)^3-u^3|\asymp|z|$
on the support. Derivatives of higher order are $O_j(D_v|z|)$. Integration by parts gives a bound
$\ll_J(1+D_v|z|)^{-J}$ for the inner integral. Integrating over $z$ gives $O(D_v^{-d_v})$ for the
square. Outside the original frequency box further integrations by parts give the same bound with
arbitrary decay in the dyadic factors $Z_v$. Multiplication over $v$ and summation over $\eta$ yield
\eqref{eq:kr}.

By orthogonality it suffices in \eqref{eq:kclass2} to count the pairs satisfying $x^4\equiv y^4\pmod\qq$. For each $\pp^e\Vert\qq$, either both $x,y$ are divisible by $\pp^{\lceil e/4\rceil}$ or $v_\pp(x)=v_\pp(y)=t<e/4$. In the latter case, on dividing $x,y$ by $\varpi^t$, their quotient is a fourth root of unity modulo $\pp^{e-4t}$. Thus each $x$ determines $O_K(1)$ residue classes for $y$ modulo $\pp^{e-3t}$. The number of fourth roots of unity is uniformly bounded also at the dyadic primes, by the $\pp$-adic logarithm on a sufficiently deep subgroup of the principal units.

Combining these conditions by the Chinese remainder theorem gives $x\in\mathfrak a$ and, for each
such $x$, a residue class for $y$ modulo an ideal $\mathfrak b$. There are $O_\eps(N^\eps)$ choices,
including the choices of roots of unity. Put $a=\NN\mathfrak a$ and $b=\NN\mathfrak b$. At $\pp$ the
exponent in $\mathfrak a\mathfrak b$ is either $2\lceil e/4\rceil$ or $e-2t$, so $ab\ge
c(\qq)^{-1}$. For each choice, count the nonzero $x\in\mathfrak a$ first, then the $y$ in the
prescribed class modulo $\mathfrak b$. By Lemma~\ref{lem:kpack} the number of pairs is
\[
    \ll (N^\lambda/a)(1+N^\lambda/b)
    \ll N^\lambda+N^{2\lambda}c(\qq).
\]
Summing over these choices and multiplying by $Q/N^{2\lambda}$ proves \eqref{eq:kclass2}.
\end{proof}

\subsection{Summation over the moduli}
For $U\ge2$ the multiplicative functions in the table satisfy
\begin{align}
 \sum_{Q\le U}Q b_3(\qq)b_4(\qq)^2c(\qq)&\ll_\eps U^\eps,\nonumber\\
 \sum_{Q\le U}Q b_3(\qq)b_4(\qq)^2&\ll_\eps U^{1/2+\eps}.
 \label{eq:keuler3}
\end{align}
Both sums run over integral ideals $\qq$ with $Q=\NN\qq\le U$. In the first Euler product the terms
for $\pp^e$ with $e=1,2,3,4$ have exponents $-3/2,-8/3,-2,-4/3$ in $q$, respectively. For $e\ge5$
the exponent is at most $-e/3$. In the second sum insert $Q^{-1/2-\eps}$ before forming the Euler
product. The exponent for $e=1$ becomes $-1-\eps$, and those for $e\ge2$ are strictly less than $-1$
and decrease linearly for $e\ge4$. This proves \eqref{eq:keuler3}.

\begin{proof}[Proof of Proposition~\ref{six}]
Starting from $j=3$, we prove \eqref{z:tail} successively for $j=2$ and $j=1$. Put $m=7-j$,
$N=M^{\lambda_j}$, $R=P^{\lambda_j}$ and
\[
      u_i=\lambda_{i+j-1}/\lambda_j\quad(1\le i\le m),
      \qquad S'=\sum_{i=1}^m u_i .
\]
Then $u_1=1$ and $u_2=r=13/16$. Write
\[
                     W=\prod_{i=2}^m|f_{u_i}|^2 .
\]
By the induction hypothesis $\int W\ll_\eps N^{1-S'+\eps}$. We have to show that $\int
|f_1|^2W\ll_\eps N^{-S'+\eps}$. By \eqref{p:short}, the two variables in the longest range differ by
$O(R^a)$ at every infinite place. The diagonal contributes $O(N^{-1}\int W)$, and the remaining
contribution is $N^{-2}\int GW$.

For $B_{R^{3+a}}(\alpha)>N^{\theta_0}$, Lemma~\ref{lem:ksharpweyl} gives
$|G|\ll_\eps N^{1+a-\theta_0/4+\eps}$. Applying this bound and the induction hypothesis with
$\delta$ in place of $\eps$, we obtain
\[
  N^{-2}\int_{B_{R^{3+a}}(\alpha)>N^{\theta_0}} |G| W
       \ll_\delta N^{-S'+(1-\theta_0)/4+2\delta}.
\]
Given $\eps>0$, first choose $\theta_0<1$ sufficiently close to one and then $\delta>0$ sufficiently
small that $(1-\theta_0)/4+2\delta<\eps$.

On the remaining arcs write $\alpha=b+\beta$ with $QD\le N^{\theta_0}$ and divide the ranges of
$\max(1,R^{3+a}|\beta_v|)$ into dyadic intervals. Choose one representative $b$ for each character.
In estimating the integral of $|G|W$ from above we may sum over all admissible shifts $\beta\in V$,
allowing overlaps modulo $\OO^\vee$. For each dyadic box we first sum over the characters at fixed
$\beta$ and then integrate over $\beta$.

The box has measure $O(N^{-3-a}D)$. Thus \eqref{eq:kG}, together with the normalisation, supplies
the factor $N^{-2}NH N^{-3-a}=N^{-4}$ apart from $N^\eps$. Apply \eqref{eq:kr} to $f_r$ and
\eqref{eq:kclass2} to $f_{u_3}$, extending the sum over primitive characters to all additive
characters modulo $\qq$ in the mean square. With the trivial bounds for $i\ge4$ the contribution of
this box is at most a constant times $N^{-4+\eps}$ times
\[
 \sum_{Q\le N^{\theta_0}} Q b_3(\qq)b_4(\qq)^2
     \big(c(\qq)+N^{-u_3}\big)
            D^{-1}(1+QD/N^r)^2
\]
where the sum is restricted by $QD\le N^{\theta_0}$. In both cases $u_3>1/2$, so \eqref{eq:keuler3}
bounds the sum without its last factor by $O_\eps(N^\eps)$. Since $QD\le N$, we have
\[
          D^{-1}(1+QD/N^r)^2\ll 1+QN^{1-2r}.
\]
Thus the last factor is bounded for $Q\le N^{2r-1}$.

For $Q>N^{2r-1}$ we apply Weyl's inequality to the remaining sums. For each $i\ge4$ we have
$1/3<u_i<2r-1$, whence $Q>N^{u_i}$. If $b'\ne b$ with $Q'=\NN\cond e_{b'}$ were to satisfy
$Q'D_{R^{4u_i}}(\alpha-b')\le N^{u_i}$, then \eqref{separate} would give
\[
          1\ll QQ'\nu(b-b')\ll N^{\theta_0-3u_i}.
\]
To obtain the upper bound, use $4u_i\le3+a$ and the triangle inequality at each place, which gives
$\nu(b-b')\ll N^{-4u_i}D D_{R^{4u_i}}(\alpha-b')$. Since $\theta_0<3u_i$, this is impossible for
large $N$. Hence $B_{R^{4u_i}}(\alpha)>N^{u_i}$, and Lemma~\ref{lem:ksharpweyl} gives
$|f_{u_i}|^2\ll_\eps N^{-u_i/4+\eps}$. The exponents in \eqref{z:tuple} give the following bounds.
\[
\begin{array}{c|cc}
 m & S'\text{ at most}&\sum_{i=4}^m u_i\text{ at least}\\ \hline
 5&3.622&1.12\\
 6&3.943&1.45
\end{array}
\]
Indeed $S'$ equals $3215/888$ for $m=5$ and $56003/14208$ for $m=6$. The last column follows from
$(\lambda_5+\lambda_6)/r>1.12$ and $\lambda_4+\lambda_5+\lambda_6>1.45$, respectively. In either
case
\[
          S'+2-2r-\tfrac14\sum_{i=4}^m u_i<4.
\]
The contribution from $Q>N^{2r-1}$ is therefore
\[
       \ll_\eps N^{-4+2-2r-\sum_{i=4}^m u_i/4+\eps},
\]
whereas $Q\le N^{2r-1}$ contributes $O_\eps(N^{-4+\eps})$. The $O_K((1+\log N)^d)$ possible dyadic
boxes are absorbed in $N^\eps$ on decreasing the initial $\eps$. This proves \eqref{z:tail} for both
$j=2$ and $j=1$.

\end{proof}

\section{Quartic exponential sums over prime elements}\label{prime}

Put $N=R^d$ and $L_R=\log N$. Unless otherwise specified, sums over prime elements will henceforth
be restricted to $\pi$ for which $(\pi)$ has residue degree one. For a fixed smooth weight $W$ write
\begin{equation}\label{primeweight}
 F(\alpha)=\frac1N\sum_{\pi\ {\rm prime}}
                  W(\pi/R)\log \nu(\pi)\,e_\alpha(\pi^4).
\end{equation}
For $D>0$ let $\mathfrak M_D(R)$ denote the union of the major arcs in $\T$ defined by
\[
    \alpha=b+\beta,\qquad b\in K,\quad Q=\NN\cond e_b\le L_R^D,\quad
              |\beta|_\infty\le R^{-4}L_R^D .
\]
We take one representative $b$ modulo $\OO^\vee$ for each character. By \eqref{separate} these arcs
are disjoint for sufficiently large $R$. Put
\[
 c_K=\frac{w_K}{2^{r_1}\pi^{r_2}h_K\operatorname{Reg}_K},\qquad
 I_W(t)=\int_V W(u)e_t(u^4)\dd u,
\]
where $w_K$, $h_K$ and $\operatorname{Reg}_K$ are the number of roots of unity in $K$, the class
number and the regulator, respectively. In the definition of the regulator the complex places have
weight two.

\begin{proposition}\label{th:kminor}
For fixed $D,B>0$ we have uniformly on $\mathfrak M_D(R)$
\begin{equation}\label{z:pnt}
 F(b+\beta)=c_K S(e_b) I_W(R^4\beta)+O_{B,D}(L_R^{-B}).
\end{equation}
Given $B>0$ there is $D_0(B)$ such that for every fixed $D\ge D_0(B)$,
\begin{equation}\label{plog}
     \sup_{\alpha\notin\mathfrak M_D(R)} |F(\alpha)|\ll_B L_R^{-B}.
\end{equation}
\end{proposition}

\subsection{The major arcs}
We apply Mitsui's prime number theorem \cite{mitsui} in the form given by Kai
\cite[Theorem~1.2.1]{zKai}. Let $\mathcal C$ be an open convex subset of $\{x\in V:|x|_\infty\ll
R\}$. In Kai's theorem take $X=C_K R$ with $C_K$ large enough that $|x|_\infty<X$ throughout
$\mathcal C$, and choose a fixed exponent $A>\max(1,D)$. Since $L_R=d\log R$, we have
$L_R^D<(\log X)^A$ for sufficiently large $R$. Thus for $Q=\NN\qq\le L_R^D$ and a reduced
residue class $a\bmod\qq$ we have
\[
 \sum_{\substack{\pi\in\mathcal C\ {\rm prime}\\\pi\equiv a\bmod\qq}}
                  \log\nu(\pi)
    =\frac{c_K}{\varphi(\qq)}\operatorname{vol}(\mathcal C)
         +O_{K,D}(N\exp(-c\sqrt{L_R})),
\]
where the sum here includes prime elements of every residue degree. The implied constant may be ineffective.

On the support of $W(\pi/R)$ we have $\nu(\pi)\asymp N$. Hence $(\pi)$ is coprime to $\qq$ for large
$R$. Partition a box containing the support of $W$ into cubes of side $L_R^{-J}$, choosing the faces
to avoid $R^{-1}\OO$. On each cube the oscillation of $W(u)e_{R^4\beta}(u^4)$ is $O(L_R^{D-J})$.
Mitsui's theorem with modulus $\OO$ bounds the sum of the logarithmic weights in the original box by
$O(N)$. Thus replacing the smooth factor on each cube by a constant introduces a total error
$O(L_R^{D-J})$ after normalisation. Apply the displayed formula on the dilated cubes and sum over
$a$ with weight $e_b(a^4)$. The number of cubes and residue classes is bounded by a fixed power of
$L_R$, so choosing $J$ sufficiently large gives \eqref{z:pnt} with all residue degrees included.

The contribution before normalisation from prime ideals of residue degree at least two is
$O_K(N^{1/2}L_R^{O(1)})$. Indeed, the rational prime below such an ideal is $O(N^{1/2})$, at most
$d$ prime ideals lie above it, and each has a uniformly bounded number of generators in
$R\,\operatorname{supp} W$ by Dirichlet's unit theorem, since $\operatorname{supp} W$ is compact
and disjoint from the coordinate hyperplanes. This proves
\eqref{z:pnt}. The same bound holds for generators of ideals $\pp^j$ with $j\ge2$, by the estimate
for the number of ideals of bounded norm. We may therefore use the von Mangoldt function of ideals
in proving \eqref{plog}.

\subsection{Simultaneous approximation of the leading coefficients}
\begin{lemma}\label{inverse}
Let $P_0(x)=\sum_\mu c_\mu x^\mu$ be a real polynomial of degree $l\ge1$ in $m$ variables, and put
$e(t)=\exp(2\pi i t)$. There is a constant $C=C(l,m)$ with the following property. Let
$0<\delta<1/2$ and let $\mathcal I$ be a product of intervals of $H_i\ge\delta^{-C}$ consecutive
integers. If
\[
             \left|\sum_{x\in\mathcal I}e(P_0(x))\right|
                          \ge \delta\prod_i H_i ,
\]
then there is an integer $1\le b\le\delta^{-C}$ such that
\[
               \|bc_\mu\|\le\delta^{-C}\prod_i H_i^{-\mu_i}
                          \qquad(|\mu|=l).
\]
Here $\|\cdot\|$ denotes distance to the nearest integer.
\end{lemma}
\begin{proof}
Fix $\mu$ with $|\mu|=l$, and choose $j$ with $\mu_j>0$. Write $e_i$ for the $i$th coordinate
vector. We apply Weyl differencing $\mu_i$ times in each coordinate $i\ne j$ and $\mu_j-1$ times in
the $j$th coordinate. For a single step in direction $i$, Cauchy's inequality in the remaining
coordinates followed by expansion of the square bounds the squared modulus of the normalised sum by
\[
 \frac{1}{H_i}\sum_{|h|<H_i}
  \left|\frac{1}{\prod_k H_k}
      \sum_{x,\,x+h e_i\ {\rm in\ the\ box}} e(\Delta_{h e_i}P_0(x))\right|,
\]
where both arguments in the inner sum belong to $\mathcal I$. At subsequent steps we retain the
original normalising factors, extending by zero outside the intersection of the shifted boxes.
Cauchy's inequality in the earlier shifts introduces a bounded factor at each step.

After $l-1$ differences the phase is linear, with coefficient of $x_j$ equal to
$(\prod_i\mu_i!)c_\mu$ times the product of the shifts. No other monomial contributes to this
coefficient. By the geometric progression estimate in $x_j$, for a proportion $\gg\delta^{O(1)}$ of
the tuples of shifts this coefficient lies within $\delta^{-O(1)}/H_j$ of an integer. The tuples
with a zero shift may be omitted by taking $C$ sufficiently large.

We remove the shifts one at a time. Suppose that $\|h\vartheta\|\le u$ for at least $\sigma H$
integers $1\le h\le H$, where $u<c\sigma$ and $H>C_1/\sigma^2$, with $c$ sufficiently small and
$C_1$ sufficiently large. Two of these integers differ by some $1\le b\le2/\sigma$. Put
$v=\|b\vartheta\|\le2u$. If $v>0$, counting in progressions modulo $b$ gives
\[
        \sigma H\ll (b+Hv)(1+u/v).
\]
Indeed, in each progression the successive arguments differ modulo one by $\pm v$. They meet
$O(1+Hv/b)$ translates of $[-u,u]$, with $O(1+u/v)$ terms in each. The terms $b$, $Hv$ and $Hu$ on
the right can be absorbed into the left side, leaving $v\ll u/(\sigma^2H)$. This conclusion also
holds for $v=0$.

Fix the signs of the shifts by the pigeonhole principle. If a proportion $\eta$ of the tuples
satisfy the approximation, then for at least a proportion $\eta/2$ of the choices of the other
shifts, at least a proportion $\eta/2$ of the values of the remaining shift are admissible. Apply
the preceding argument and choose a common $b$ by the pigeonhole principle. Repeating this for each
shift supplies one factor $H_i^{-1}$ for each difference in direction $i$. Since the number of steps
depends only on $l$ and $m$, all multipliers and losses are bounded by powers of $\delta^{-1}$. The
initial size condition on the $H_i$ suffices on increasing $C$. Including the factorials and taking
the product of the resulting denominators over $|\mu|=l$ proves the lemma.

\end{proof}

\subsection{The minor arcs}
Suppose that $|F(\alpha)|>L_R^{-B}$. To prove \eqref{plog} it suffices to find $b\in K$ such that
\begin{equation}\label{invgoal}
        \NN\cond e_b\le L_R^{O_B(1)},\qquad
        |\alpha-b|_\infty\le R^{-4}L_R^{O_B(1)}
\end{equation}
for some representative of $\alpha$ modulo $\OO^\vee$. The exponents may depend on $K$ and $W$.

Let $\mu_K$ and $\Lambda_K$ denote the M\"obius and von Mangoldt functions on integral ideals. Thus
$\Lambda_K(\pp^j)=\log\NN\pp$ for $j\ge1$ and $\Lambda_K$ vanishes otherwise. The estimates for
higher residue degrees and prime ideal powers in the proof of \eqref{z:pnt} allow us to replace the
prime sum by the sum over $0\ne x\in\OO$ with weight $\Lambda_K((x))$. We use Vaughan's identity
\cite{zV} for ideal convolution with $U=L_R^T$,
\begin{equation}\label{vaughan}
 \Lambda_K=\mu_{\le U}*\log\NN+\Lambda_{\le U}
 -(\mu_{\le U}*\Lambda_{\le U})*1+\mu_{>U}*(1*\Lambda_{>U}).
\end{equation}
Here the subscripts restrict the ideal norm, and $1$ denotes the constant function. To verify the
identity, expand the last term and use $\mu_K*1=\delta_{\OO}$ and $1*\Lambda_K=\log\NN$, where
$\delta_{\OO}$ is supported on the unit ideal and takes the value one there. The term $\Lambda_{\le
U}$ vanishes on the support for sufficiently large $R$. At least one of the other three sums
therefore has modulus $\gg NL_R^{-B}$ before normalisation.

In the first and third terms the divisor $\mathfrak a\mid(x)$ has norm $m\le U^2$. Since
$m\OO\subseteq\mathfrak a$, the condition $x\in\mathfrak a$ is a union of at most $m^d$ classes
$x=c+my$, with $y\in\OO$. Choose representatives $c$ in a fundamental parallelepiped for $m\OO$.
Both the number of ideals and classes and the absolute values of their coefficients are bounded by
powers of $L_R$.

In each class the coordinates of $y$ in an integral basis lie in a box of side $O(R/m)$. Expand the
smooth weight in a Fourier series in $my/R$ on a slightly larger box. By integration by parts the
sum of the absolute values of the coefficients is $O(L_R)$, also when the weight includes
$\log(\nu(x)/m)$, since the support avoids the coordinate hyperplanes. Consequently a Type I sum of
the indicated size yields a normalised exponential sum of modulus at least $L_R^{-O_{B,T}(1)}$ with
phase
\[
                \Tr(\alpha(c+my)^4)+\text{a linear polynomial in }y .
\]
The side lengths are $\asymp R/m$. Lemma~\ref{inverse} gives a common denominator $\le
L_R^{O_{B,T}(1)}$ for the leading coefficients, with error after multiplication $\ll
R^{-4}L_R^{O_{B,T}(1)}$. We include the factor $m^4$ from the leading coefficients in the common
multiplier.

In the last term of \eqref{vaughan} write $(x)=\mathfrak a\mathfrak b$ with both ideal norms greater
than $U$. For each ideal class fix an integral ideal $\mathfrak c$ in the inverse class. For every
$\mathfrak a$ in the given class choose one balanced generator $a$ of $\mathfrak a\mathfrak c$. Then
$x=ab$ with $b\in\mathfrak c^{-1}$ and $\mathfrak b=(b)\mathfrak c$. Allowing all such $b$ counts
each pair $(x,\mathfrak a)$ exactly once. For this Type II sum fix a representative of
$\alpha\in\T$ in $V$ and denote it again by $\alpha$.

Split the range of $(\NN\mathfrak a)^{1/d}$ into dyadic intervals $[A,2A)$. In fixed bases of $\OO$
and $\mathfrak c^{-1}$ the coordinates of $a$ and $b$ lie in boxes of side lengths $\asymp A$ and
$\asymp R/A$, respectively. Both lengths are $\gg L_R^{T/d}$. The two arithmetic coefficients are
bounded in modulus by $1$ and $O(L_R)$, the latter by $1*\Lambda_K=\log\NN$.

To separate the variables in $W(ab/R)$, insert smooth cutoffs on the two boxes and expand in a
Fourier series in $a/A$ and $bA/R$. The sum of the absolute values of the Fourier coefficients is
uniformly bounded. Absorb the resulting linear phases into the coefficients of the bilinear sum.
Since there are $O_K(L_R)$ dyadic intervals, for some choice of the boxes we obtain
\[
       \left|\mathop{\rm Avg}_{a,b}\xi_a\eta_b e_\alpha(a^4b^4)\right|
            \gg L_R^{-C_1},\qquad |\xi_a|,|\eta_b|\le1,
\]
where $C_1$ is independent of $T$. The averages are over the full boxes, with coefficients extended
by zero. Although $ab$ need not belong to $\OO$ on the full boxes, the fixed representative
of $\alpha$ defines the phase $\exp(2\pi i\Tr(\alpha a^4b^4))$ for every pair $(a,b)$.
Applying Cauchy's inequality successively in $a$ and $b$, we deduce that
\[
    \mathop{\rm Avg}_{a,a',b,b'}
       e_\alpha\big((a^4-a'^4)(b^4-b'^4)\big)\gg L_R^{-4C_1}.
\]
The left side is nonnegative, as the average over $b,b'$ for fixed $a,a'$ is a squared modulus. We
can now fix $T$ large enough to apply Lemma~\ref{inverse} in degree eight. Each monomial of degree
eight has degree four in the coordinates of $a,a'$ and degree four in those of $b,b'$. Thus the
error after multiplication by the common denominator is
\[
       \ll L_R^{O_B(1)}A^{-4}(R/A)^{-4}=R^{-4}L_R^{O_B(1)}.
\]

Fix an integral basis $\omega_1,\ldots,\omega_d$ of $\OO$. In the Type I sum the leading
coefficients, after accounting for $m^4$, include fixed nonzero integer multiples of
$\Tr(\alpha\omega_1^3\omega_i)$ for $1\le i\le d$. In the Type II sum the corresponding coefficients
involve $\Tr(\alpha\omega_1^3\omega_i\gamma^4)$, where $\gamma$ is a fixed basis element of
$\mathfrak c^{-1}$. Multiplication by either $\omega_1^3$ or $\omega_1^3\gamma^4$ takes a $\Q$-basis
of $K$ to a $\Q$-basis. Changing basis and clearing the fixed denominators, we obtain an integer
$1\le m_0\le L_R^{O_B(1)}$ satisfying
\[
       \|m_0\Tr(\alpha\omega_i)\|\ll R^{-4} L_R^{O_B(1)}
                                   \quad(1\le i\le d).
\]
Here $T$ has been fixed in terms of $B$, $K$ and $W$. Rounding the coordinates of $m_0\alpha$ in the
trace-dual basis and dividing by $m_0$ gives $b\in m_0^{-1}\OO^\vee$ with $|\alpha-b|_\infty\ll
R^{-4}L_R^{O_B(1)}$. Since $\cond e_b$ contains $m_0\OO$, its norm is at most $m_0^d$. This proves
\eqref{invgoal} and hence Proposition~\ref{th:kminor}.\qed

\section{Large values of quartic exponential sums over prime elements}\label{z:sample}
Return to the notation $M=P^d$, and put $L=\log M$. For $1\le j\le6$ let $F_j$ denote the prime sum
\eqref{primeweight} with $R=P^{\lambda_j}$ and weight $W_j$. Put
\[
             g(\alpha)=\prod_{j=2}^6|F_j(\alpha)|^2 .
\]
Applying \eqref{z:tail} with $j=1,2$, respectively, we obtain
\begin{equation}\label{z:pair}
  \int |F_1|^2g\ll_\eps M^{-\Lambda+\eps},\qquad
  \int g\ll_\eps M^{1-\Lambda+\eps}.
\end{equation}
Indeed, orthogonality expresses each integral as a sum of nonnegative weights over solutions of a
quartic equation. We may drop the primality conditions and bound each logarithmic weight by $O(L)$.
The resulting powers of $L$ are absorbed in $M^\eps$ on decreasing the initial $\eps$.
\subsection{Auxiliary Weyl sums}
For each $j$ choose a smooth function $\phi_j(u)=\prod_{v\mid\infty}\phi_{j,v}(u_v)$ with
nonnegative factors and $\phi_j\ge1$ on the support of $W_j$. Take its support in a slightly
enlarged box still satisfying the conditions at the beginning of Section~\ref{p:four}.
Let $K_{\lambda_j}$ be the normalised Weyl sum $f_{\lambda_j}$
of Section~\ref{z:outer} with $R=P$ and weight $\phi_j$. The two occurrences of
$\lambda_5=\lambda_6$ may have different weights. Define multiplicative functions $\kappa$ and $w$
on integral ideals by
\[
 \kappa(\pp^{4u+v})=q^{-u}\times
 \begin{cases}1&v=0,\\q^{-1/2}&v=1,\\q^{-1}&v=2,3,\end{cases}
 \quad w(\qq)=C^{\omega(\qq)}\kappa(\qq),
\]
where $u\ge0$, $0\le v<4$, $q=\NN\pp$, and $\omega(\qq)$ is the number of distinct prime ideal
divisors of $\qq$. We take $C$ sufficiently large in terms of $K$. For $\alpha=b+\beta$, put
$\qq=\cond e_b$, $Q=\NN\qq$ and $D_\lambda=D_{P^{4\lambda}}(\beta)$. For fixed $\eta>0$ and
$QD_\lambda\le M^{\lambda-\eta}$ we have
\begin{equation}\label{eq:kernelnew}
 |K_\lambda(\alpha)|\ll_J w(\qq) D_\lambda^{-J}+O_J(M^{-J})
\end{equation}
for every fixed $J>0$. Indeed, in the completion argument of Lemma~\ref{lem:kthree}, the nonzero
frequencies contribute $O_J(M^{-J})$ and the integral at frequency zero is $O_J(D_\lambda^{-J})$ by
repeated integration by parts.

It remains to estimate the normalised complete sum with phase $x^4$ modulo $\pp^h$. At odd primes
the Weil bound gives $O(q^{-1/2})$ for $h=1$. For $h\ge2$ the sum over units vanishes by
Proposition~\ref{series}. Substituting $x=\varpi y$ in the remaining sum gives $q^{-1}$ times the
normalised sum modulo $\pp^{\max(0,h-4)}$, with the sum for the unit ideal taken to be one. At
dyadic primes the same recurrence holds for $h\ge2v_\pp(4)+2$. The finitely many smaller exponents
at these primes can be accounted for by increasing $C$. Multiplication over prime ideals gives the
weight $w(\qq)$ in \eqref{eq:kernelnew}.

Fix $0.99<\theta<1$ and put $\mathcal A=\{\alpha\in\T:B_{P^4}(\alpha)\le M^\theta\}$. By Lemma~\ref{lem:ksharpweyl},
\begin{equation}\label{eq:minornew}
 \sup_{\T\setminus\mathcal A}|K_1|\ll_\eps M^{-\theta/8+\eps}.
\end{equation}
For $b\in K$ with $\NN\cond e_b=v$, the same lemma gives
\[
 |K_\lambda(b)|\ll_\eps M^\eps
 (v^{-1}+M^{-\lambda}+v M^{-4\lambda})^{1/8}.
\]
Indeed, for any $b'\ne b$ with $Q'=\NN\cond e_{b'}$, the separation estimate \eqref{separate} gives
$Q'D_{P^{4\lambda}}(b-b')\gg M^{4\lambda}/v$. For $b'=b$ the product in the definition of
$B_{P^{4\lambda}}$ is $v$.
\subsection{A weighted mean value over the arcs}
We need a bound uniform in the translate of $g$. The exponent of $\log M$ in this bound must be
independent of the saving required on the minor arcs.
\begin{proposition}\label{sampleprop}
Let $\rho=149/100$. There is a constant $C_0$ such that
\begin{equation}\label{eq:shiftedweight}
 \sup_{t\in\T}\int_{\mathcal A}|K_1(\alpha)|^\rho
                            g(t+\alpha)\dd\alpha\ll M^{-4} L^{C_0}.
\end{equation}
\end{proposition}
A factor $M^\eps$ in place of $L^{C_0}$ would be too large for the application of \eqref{plog}. We
accordingly estimate the sum over the conductors before integrating over the arcs.

Write $\qq_\chi$ for the conductor of an additive character $\chi$ of finite order. For dyadic
$R\ge1$ let $\mathcal X_R$ be the set of all such characters with $R\le\NN\qq_\chi<2R$, identified
with their representatives in $\T$. In the rest of this section $R$ denotes a bound for conductor
norms. We shall prove that
\begin{equation}\label{eq:sample}
 \sup_{z\in\T}\sum_{\chi\in\mathcal X_R}w(\qq_\chi)^\rho g(z+\chi)
                   \ll L^{C_1}\qquad(R\le M^{\theta}).
\end{equation}
To deduce \eqref{eq:shiftedweight}, apply \eqref{eq:kernelnew} with $\lambda=1$ and $\eta=1-\theta$.
Fix $\beta$, apply \eqref{eq:sample} with $z=t+\beta$, and then integrate. For sufficiently large
$J$ the integral of $D_1^{-J\rho}$ over $V$ is $O(M^{-4})$ by the substitution $y=P^4\beta$. There
are $O(L)$ dyadic ranges for $R$.

For the error term in \eqref{eq:kernelnew} we integrate only over $QD_1\le M^\theta$. For each of
the $O(M^{2\theta})$ centres this set of shifts has measure $O(M^{-4+\theta}L^d)$, by dyadic
subdivision at the infinite places. Since $g\ll L^{10}$, the total error is negligible on taking $J$
large. In these estimates we have integrated over all admissible representatives in $V$, counting
overlaps modulo $\OO^\vee$ with their multiplicities. This is permissible by positivity.

\subsection{A large sieve bound for the shorter sums}
The frequencies occurring in $g$ lie in a box of side $O(P^{4\lambda_2})$ in integral basis
coordinates. By \eqref{separate} distinct elements of $\mathcal X_R$ are separated modulo $\OO^\vee$
by $\gg R^{-2/d}$. Consequently, uniformly in $z\in\T$,
\begin{equation}\label{eq:bandsample}
 \sum_{\chi\in\mathcal X_R}g(z+\chi)
   \ll M^{4\lambda_2}\int_\T g\ll_\eps M^{B+\eps},
 \qquad B=4\lambda_2+1-\Lambda<0.317 .
\end{equation}
For the first inequality, choose a smooth cutoff equal to one on the box of frequencies of $g$, and
let $\mathcal K$ be the trigonometric polynomial with these Fourier coefficients. Then $g=g*\mathcal
K$. Poisson summation gives
\[
 |\mathcal K(t)|\ll_J M^{4\lambda_2}(1+P^{4\lambda_2}\|t\|)^{-J},
\]
where $\|t\|$ denotes the distance to $\OO^\vee$. Since $R\le M^\theta$ and $2<4\lambda_2$, the
separation of the characters is $\gg P^{-4\lambda_2}$. Summing the last bound over the characters in
successive annuli gives $\sum_{\chi\in\mathcal X_R}|\mathcal K(t+\chi)|\ll M^{4\lambda_2}$ uniformly
in $t$. Positivity of $g$ now gives the first inequality, and the second follows from
\eqref{z:pair}. In particular, $B=4381/14208$.

\subsection{A mean square modulo an ideal and sums of multiplicative weights}
For an integral ideal $\mathfrak b$ of norm $Q\le2M^\theta$ we have
\begin{equation}\label{eq:unitsecond}
 \sum_{\chi\bmod\mathfrak b}|F_2(z+\chi)|^2
       \ll L^{C_2} C^{\omega(\mathfrak b)}(1+Q/M^{\lambda_2}).
\end{equation}
The sum is over all additive characters modulo $\mathfrak b$, including the imprimitive ones. For
prime elements coprime to $\mathfrak b$, orthogonality imposes $x^4\equiv y^4\bmod\mathfrak b$.
Given $x$, there are at most $C^{\omega(\mathfrak b)}$ possible residue classes for $y$, by the
bound for the number of fourth roots of unity used in Lemma~\ref{lem:kthree}. Each class contains
$O(1+M^{\lambda_2}/Q)$ elements in the box of summation. This gives \eqref{eq:unitsecond} for the
terms coprime to $\mathfrak b$. Each prime ideal dividing $\mathfrak b$ has a bounded number of
generators in this box. The mean square of the omitted sum is therefore $\ll L^{O(1)}Q
M^{-2\lambda_2}$, which is admissible.

For $0<\rho<2$ and $u>0$ we also require the estimates
\begin{align}
 \sum_{Q\sim R}w(\qq)^\rho &\ll_\eps R^{1-\rho/2+\eps},\nonumber\\
 \sum_{\substack{Q\sim R\\\kappa(\qq)>R^{-u}}}w(\qq)^\rho
       &\ll_\eps R^{(3-\rho)u-1/2+\eps}.\label{eq:kapcount}
\end{align}
Both sums are over ideals $\qq$ with $R\le Q=\NN\qq<2R$. Write $\qq=\mathfrak a\mathfrak
b^2\mathfrak c^3\mathfrak e^4$, with $\mathfrak a,\mathfrak b,\mathfrak c$ squarefree and pairwise
coprime, and denote the four norms by $a,b,c,e$, respectively. Thus $Q=ab^2c^3e^4$ and
$\kappa(\qq)=a^{-1/2}b^{-1}c^{-1}e^{-1}$. In fixed dyadic intervals for these four norms there are
$O(abce)$ choices of the four ideals. The first estimate follows from $abce\,\kappa(\qq)^\rho\le
Q^{1-\rho/2}$. For the second use $abce\le Q^{-1/2}\kappa(\qq)^{-3}$ and $\kappa(\qq)>R^{-u}$.

Here and below we absorb the number of dyadic intervals and the factors $C^{O(\omega(\qq))}$ into $R^\eps$.

\subsection{Proof of Proposition~\ref{sampleprop}}
We prove \eqref{eq:sample} by dividing the range of the conductor norm into three parts.

For $R\ge M^{0.86}$ we have $w(\qq)\ll_\eps R^{-1/4+\eps}$ when $Q\sim R$. The assertion follows from \eqref{eq:bandsample}, since $0.86\rho/4>0.317$.

For $M^{0.70}\le R\le M^{0.86}$ put $s=\log R/\log M$. We separate the ideals according as $\kappa(\qq)\le R^{-u}$ or $\kappa(\qq)>R^{-u}$, choosing $u$ as follows.
\[
\begin{array}{c|c|cc}
 s & u & \min s\rho u & \min\{s(1/2-(3-\rho)u)-(s-r)_+\}\\ \hline
 [0.70,0.82]&0.31&0.32333 & >0.018\\
 {[0.82,0.86]}&0.265&0.323777 & >0.038
\end{array}
\]
In the first case \eqref{eq:bandsample} gives a bound $\ll_\eps M^{B-s\rho u+\eps}$, and $s\rho
u>0.317$. In the second case apply \eqref{eq:unitsecond} and the second estimate in
\eqref{eq:kapcount}, bounding the remaining sums by $O(L)$. This gives
\[
 \ll_\eps M^{s((3-\rho)u-1/2)+(s-r)_++\eps}.
\]
The last column shows that the exponent is negative for sufficiently small $\eps$.

Suppose that $R\le M^{0.70}$. The contribution from $\kappa(\qq)>R^{-0.31}$ is bounded by a power of $L$ by \eqref{eq:unitsecond} and \eqref{eq:kapcount}, since $(3-\rho)0.31<1/2$ and $R<M^r$. Put $h=\prod_{j=3}^6 F_j$. The same estimates give a bound $\ll L^{O(1)}$ for the contribution from $|h(z+\chi)|^2\le R^{-0.26}$, since $0.26>1-\rho/2$.

Let $\mathcal H$ consist of the remaining characters, for which $\kappa(\qq_\chi)\le R^{-0.31}$ and
$|h(z+\chi)|^2>R^{-0.26}$. We claim that
\[
 \sum_{\chi\in\mathcal H}|h(z+\chi)|^2\ll_\eps L^{C_3} R^{1/4+\eps}.
\]
Put $b_\chi=h(z+\chi)$ and $S=\sum_{\chi\in\mathcal H}|b_\chi|^2$. We use the usual duality argument
for large values of exponential sums. Expand the four prime sums in $S=\sum_{\chi\in\mathcal
H}\overline{b_\chi}h(z+\chi)$ and apply Cauchy's inequality in the four prime variables. With
$X_j=P^{\lambda_j}$, $Y=\prod_{j=3}^6 X_j^d$ and $T(\mathbf x)=\sum_{j=3}^6 x_j^4$, this gives
\begin{align*}
 S^2 &\ll \frac{L^8}{Y}
 \sum_{\mathbf x\in\OO^4}\left(\prod_{j=3}^6\phi_j(x_j/X_j)\right)
 \left|\sum_{\chi\in\mathcal H}\overline{b_\chi}\chi(T(\mathbf x))\right|^2\\
 &\ll L^8\sum_{\chi,\chi'\in\mathcal H}|b_\chi b_{\chi'}|
          \prod_{j=3}^6|K_{\lambda_j}(\chi-\chi')|.
\end{align*}
Indeed, there are $O(Y)$ possible prime tuples, the four logarithmic weights have product $O(L^4)$,
and the common factor $e_z(T(\mathbf x))$ has modulus one. The majorants $\phi_j$ allow us to extend
the sum of squares to $\OO^4$. The second inequality follows by expanding the square and separating
the four variables. Here $\chi-\chi'$ denotes the additive character
$x\mapsto\chi(x)\overline{\chi'(x)}$.

Fix $\chi\in\mathcal H$ and put $v=\NN\cond(\chi-\chi')$. The conductor divides the least common
multiple of $\qq_\chi$ and $\qq_{\chi'}$, so $v\le4R^2$. For $v\le M^{0.41}$ we may use
\eqref{eq:kernelnew} with $\beta=0$ since $\lambda_6=2197/4736>0.46$. We obtain
\begin{align*}
 &\sum_{\substack{\chi'\in\mathcal H\\v\le M^{0.41}}}
       \prod_{j=3}^6 |K_{\lambda_j}(\chi-\chi')|\\
 &\qquad\ll_\eps 1+\sum_{\mathfrak c\mid \qq_\chi}
      C_4^{\omega(\mathfrak c)}
      \sum_{\NN\mathfrak l\le2R}(\NN\mathfrak l)\, w(\mathfrak l)^4
       \ll_\eps R^{1/4+\eps}.
\end{align*}
To see the first inequality, write $\cond(\chi-\chi')=\mathfrak c\mathfrak l$. For each
$\pp^a\Vert\cond(\chi-\chi')$, assign the entire power $\pp^a$ to $\mathfrak c$ if
$\pp^a\mid\qq_\chi$ and to $\mathfrak l$ otherwise. In the latter case $\pp^a\mid\qq_{\chi'}$
by the least common multiple bound above. Thus
$(\mathfrak c,\mathfrak l)=1$, $\mathfrak c\mid\qq_\chi$ and $\mathfrak l\mid\qq_{\chi'}$, whence
$\NN\mathfrak l\le2R$. For fixed $\chi$ and a prescribed conductor of norm $v$ there are at most $v$
choices for $\chi'$. Also $(\NN\mathfrak c)w(\mathfrak c)^4\le C_4^{\omega(\mathfrak c)}$ by the
definition of $\kappa$. The errors in \eqref{eq:kernelnew} contribute $O(1)$ in total since
$|\mathcal X_R|\ll R^2$.

For the second inequality put $\delta=\eps/2$. The divisor sum over $\mathfrak c$ is
$\ll_\delta R^\delta$. For the sum over $\mathfrak l$ we have
\[
 \sum_{\NN\mathfrak l\le2R}(\NN\mathfrak l)\,w(\mathfrak l)^4
 \le (2R)^{1/4+\delta}
      \sum_{\mathfrak l}(\NN\mathfrak l)^{3/4-\delta}w(\mathfrak l)^4,
\]
where the last sum runs over all nonzero integral ideals. In its Euler product the exponents
of $q$ for $\pp,\pp^2,\pp^3,\pp^4$ are $-5/4-\delta$, $-5/2-2\delta$, $-7/4-3\delta$
and $-1-4\delta$, respectively. For $a\ge1$ the term for $\pp^{a+4}$ is $q^{-1-4\delta}$
times that for $\pp^a$. Thus the Euler product converges absolutely. Combining the two
bounds gives $O_\eps(R^{1/4+2\delta})=O_\eps(R^{1/4+\eps})$, as required.

If $M^{0.41}<v\le4R^2$, then $v$, $M^{\lambda_j}$ and $M^{4\lambda_j}/v$ are all $\gg M^{0.41}$ for
$3\le j\le6$, since $4\lambda_6-2(0.70)>0.41$. Weyl's inequality at the character $\chi-\chi'$
therefore gives
\[
          \prod_{j=3}^6 |K_{\lambda_j}(\chi-\chi')|
                      \ll_\eps M^{-0.205+\eps}.
\]
For $v\le M^{0.41}$ use $2|b_\chi b_{\chi'}|\le |b_\chi|^2+|b_{\chi'}|^2$ and the preceding estimate
for the sum over $\chi'$. For the remaining pairs use $(\sum_{\chi\in\mathcal
H}|b_\chi|)^2\le|\mathcal H|S$. We conclude that
\[
 S^2\ll_\eps L^8\left(R^{1/4+\eps} S
              + M^{-0.205+\eps}|\mathcal H| S\right).
\]
By the definition of $\mathcal H$ we have $|\mathcal H|\le R^{0.26}S$. Since $0.70\cdot0.26<0.205$,
the second term on the right is $o(S^2)$ for sufficiently small $\eps$ and may be absorbed. This
proves the claim. Finally, on $\mathcal H$ we have
\[
          w(\qq_\chi)^\rho |F_2(z+\chi)|^2
                    \ll_\eps L^2 R^{-0.31\rho+\eps}.
\]
Since $0.31\rho>1/4$, the contribution of $\mathcal H$ is bounded by a power of $L$. This completes
the proof of \eqref{eq:sample} and hence of Proposition~\ref{sampleprop}.\qed

\subsection{Large values on the minor arcs}
\begin{proposition}\label{high}
Let $0<\sigma<1/16$ and choose $0.99<\theta<1$ with $16\sigma<\theta$. Put $\mathfrak
m=\T\setminus\mathfrak M_D(P)$. For each $A>0$ and all sufficiently large fixed $D$ we have
\begin{equation}\label{z:large}
       \int_{\mathfrak m\cap\{|F_1|\ge M^{-\sigma}\}} |F_1|^3g
             \ll_A M^{-4}L^{-A}.
\end{equation}
\end{proposition}
\begin{proof}
For $u\ge M^{-\sigma}$ put $\mathcal U=\{\alpha\in\T:|F_1(\alpha)|\ge u\}$ and $\mu=\int_{\mathcal
U}g(\alpha)\dd\alpha$. We may suppose that $\mu>0$. We first show that
\begin{equation}\label{level}
                  \mu\ll M^{-4}L^{C_5}u^{-2\rho}.
\end{equation}
Put $\psi=g\overline{F_1}/|F_1|$ on $\mathcal U$ and $\psi=0$ elsewhere. Write $\phi=\phi_1$ for the
smooth majorant used in defining $K_1$. Expanding $F_1$ and applying Cauchy's inequality in the
prime variable, we obtain
\begin{align*}
 u^2\mu^2
  &\le \left|\int F_1\psi\right|^2\\
  &\ll L^2 M^{-1}\sum_{x\in\OO}\phi(x/P)
               \left|\int e_\alpha(x^4)\psi(\alpha)\dd\alpha\right|^2\\
  &\le C L^2\iint_{\mathcal U^2}g(\alpha)g(\beta)
                    |K_1(\alpha-\beta)|\dd\alpha\dd\beta .
\end{align*}
The factor $L^2$ comes from bounding the square of the logarithmic weight. By \eqref{eq:minornew}
the pairs with $\alpha-\beta\notin\mathcal A$ contribute $\ll_\eps L^2
M^{-\theta/8+\eps}\mu^2=o(u^2\mu^2)$, since $\theta/8>2\sigma$. For the remaining pairs fix $\beta$,
apply H\"older's inequality in $\alpha$ with measure $g(\alpha)\dd\alpha$, and use
\eqref{eq:shiftedweight} with $t=\beta$. This gives
\[
      u^2\mu^2\ll L^2\mu^{2-1/\rho}(M^{-4} L^{C_0})^{1/\rho}.
\]
Dividing by $\mu^{2-1/\rho}$ and raising to the power $\rho$ gives \eqref{level} with
$C_5=C_0+2\rho$, independently of $D$. By \eqref{plog}, for any prescribed $B>0$ we have $|F_1|\ll
L^{-B}$ on $\mathfrak m$ once $D$ is sufficiently large. On the set $u\le|F_1|<2u$ the integral in
\eqref{z:large} is $\ll M^{-4}L^{C_5}u^{3-2\rho}$. Since $3-2\rho=1/50$, summing the geometric
progression over dyadic $u\ll L^{-B}$ gives $\ll M^{-4}L^{C_5-B/50}$. Taking $B>50(A+C_5)$ proves
the proposition.
\end{proof}

\section{The asymptotic formula and proof of Theorem~\ref{p:main}}\label{p:end}

Let $U_1,U_2,U_3$ be three sums of the form \eqref{primeweight} with $R=P$. Let $V'$ and $V''$ each
be a product of five such sums, one for each $R=P^{\lambda_j}$, $2\le j\le6$, as in \eqref{z:tuple}.
The thirteen weights may be chosen independently. Put
\[
 \mathcal F=U_1U_2U_3V'V'',\qquad
 \mathcal R(n)=\int_\T \mathcal F(\alpha)e_{-\alpha}(n)\dd\alpha.
\]
Denote the weights in the long sums by $W_1,W_2,W_3$ and those in the shorter sums by
$W_4,\ldots,W_{13}$. For $1\le i\le3$ make the change of variables $t=u^4$ in the integral
$I_{W_i}$, writing
\[
             I_{W_i}(y)=\int_V w_i(t)e_y(t)\dd t .
\]
Each $w_i$ is smooth and compactly supported, since the fourth power map is one-to-one on the box of
integration and its Jacobian does not vanish there. The singular integral is
\[
              J(z)=(w_1*w_2*w_3)(z)\prod_{i=4}^{13}\int_V W_i(u)\dd u .
\]

\begin{proposition}\label{asymptotic}
For fixed smooth weights and any $A>0$ we have, uniformly in $n\in\OO$,
\begin{equation}\label{z:main}
       \mathcal R(n)=M^{-4}\left\{\Delta c_K^{13}
             \SSS(n)J(n/P^4)+O_A(L^{-A})\right\}.
\end{equation}
\end{proposition}
\begin{proof}
Take $\sigma=3/50$ and $\theta=199/200$, so that $\theta/8-2\sigma=7/1600$. Write $\mathfrak M=\mathfrak M_D(P)$ and $\mathfrak m=\T\setminus\mathfrak M$. Divide $\mathfrak m$ into three sets according to which of $|U_1|,|U_2|,|U_3|$ is largest, choosing the least index in case of equality. On each set denote the corresponding sum by $U$. Then
\[
                    |\mathcal F|\le |U|^3|V'V''|.
\]
Where $|U|\ge M^{-\sigma}$, Cauchy's inequality bounds the integral of $|\mathcal F|$ by the
geometric mean of the integrals of $|U|^3|V'|^2$ and $|U|^3|V''|^2$. Each is $\ll_A M^{-4}L^{-A}$ by
Proposition~\ref{high}. On the subset $\mathcal B$ where $|U|< M^{-\sigma}$ we apply \eqref{z:pair}
to obtain
\begin{align}
 \int_{\mathcal B}|\mathcal F|
 &\le M^{-\sigma}\left(\int_\T |UV'|^2\int_\T |UV''|^2\right)^{1/2}
                 \notag\\
 &\ll_\eps M^{-\sigma-\Lambda+\eps}
       =M^{-4-587/355200+\eps} .\label{p:low}
\end{align}
Taking $\eps<587/355200$ and summing over the three sets, we conclude that $\int_{\mathfrak
m}|\mathcal F|\ll_A M^{-4}L^{-A}$.

Fix $D>A+1$ sufficiently large for the minor arc estimate. On a major arc $\alpha=b+\beta$ we have $\NN\cond e_b\le L^D$ and, for $2\le j\le6$,
$|P^{4\lambda_j}\beta|_\infty\le L^D P^{-4(1-\lambda_j)}$.
For $R=P^{\lambda_j}$ we have $L_R=\lambda_jL$, so we may apply \eqref{z:pnt} with $D+1$ in place of
$D$. Since $\lambda_j<1$, we may replace each of the ten shorter integrals by its value at zero with
an error smaller than any fixed negative power of $L$. The factor $S(e_b)$ occurs in all thirteen
sums.

There are $O_K(L^{2D})$ major arcs and their total measure is $O_K(M^{-4}L^{D(d+2)})$. We may
therefore choose the exponent $B$ in \eqref{z:pnt} after fixing $D$, so that the integrated error is
$O_A(M^{-4}L^{-A})$.

Summing over the primitive characters at each conductor gives the truncated singular series
\[
           \sum_{Q\le L^D} A_\qq(n)=\SSS(n)+O_K(L^{-D})
\]
by Proposition~\ref{series}. In the remaining integral put $y=P^4\beta$. The three transforms
$I_{W_i}(y)$ decrease rapidly, so extending the domain from $|y|_\infty\le L^D$ to $V$ introduces an
error $O_A(L^{-A})$ in the singular integral. With $z=n/P^4$, Fourier inversion for the trace
pairing gives
\[
     2^{2r_2}\int_V e_{-y}(z)\prod_{i=1}^3 I_{W_i}(y)\dd y
          =(w_1*w_2*w_3)(z).
\]
The substitution $y=P^4\beta$ contributes $P^{-4d}=M^{-4}$. By the normalisation in
Section~\ref{local}, the factor $2^{2r_2}$ in Fourier inversion leaves the factor $\Delta$ in the
main term. This proves \eqref{z:main}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p:main}]
We first suppose that $z=n/P^4$ lies in a fixed compact subset of $V$ on which the real coordinates
are positive and the complex coordinates are nonzero. We choose the weights so that $J(z)>0$ and
every representation counted by $\mathcal R(n)$ satisfies the required restrictions.

Fix $z$ and choose distinct positive real numbers $b_1,b_2,b_3$ with sum one. For $1\le i\le3$
choose $a_i\in V$ with $a_i^4=b_i z$, taking the positive fourth root at each real place. Let $W_i$
be positive in a neighbourhood of $a_i$. Then $w_i$ is positive in a neighbourhood of $b_i z$. If
$t_1,t_2$ are sufficiently close to $b_1 z,b_2 z$, respectively, then $w_3(z-t_1-t_2)>0$. It follows
that $(w_1*w_2*w_3)(z)>0$, and hence $J(z)>0$ whenever the ten shorter weights have positive
integrals.

The numbers $\nu(a_i)=b_i^{d/4}\nu(z)^{1/4}$ are distinct, and $|a_{i,v}|<|z_v|^{1/4}$ at every
infinite place. We can therefore take the three boxes so small that their norm ranges are disjoint
and the inequalities in \eqref{p:goal} hold throughout the dilated boxes. For the shorter sums
choose boxes with disjoint norm ranges for all variables of a given exponent, including the four
variables with exponent $\lambda_6$. Since the norms in the $j$th range are $\asymp M^{\lambda_j}$,
ranges with different exponents are disjoint for sufficiently large $P$, and all norms exceed five.
The archimedean bounds for the shorter variables follow from $\lambda_2<1$.

These choices remain valid in a neighbourhood of $z$ on which $J$ is bounded below by a positive
constant. By compactness, finitely many choices of the weights suffice. Proposition~\ref{series} and
\eqref{z:main} now give $\mathcal R(n)\gg M^{-4}$ uniformly on the compact set, with the weights
chosen as above.

By orthogonality $\mathcal R(n)$ counts the solutions of $\sum_{i=1}^{13}\pi_i^4=n$ with nonnegative
weights. The weight of a single ordered tuple is
\[
            O\left(M^{-(3+2\sum_{i=2}^6\lambda_i)}L^{13}\right).
\]
By Dirichlet's unit theorem each prime ideal has a bounded number of generators in any one of these
boxes. Dividing by the maximal weight and allowing for associates, we obtain $\gg
M^{2\Lambda-3}L^{-13}$ distinct ordered tuples of prime ideals.

For arbitrary $n$ as in the theorem take $Y=\nu(n)^{1/d}$ and $P=Y^{1/4}$. By Dirichlet's unit
theorem the vectors $(8\log|\eta_v|)_v$, with $\eta\in\OO^\times$, form a lattice of full rank in
the hyperplane $\sum_v d_v t_v=0$. Choose $\eta$ so that
\[
               (\log |n_v|-\log Y+8\log |\eta_v|)_v
\]
lies in a fixed bounded fundamental domain. Then $n'=\eta^8n$ is totally positive, and
multiplication of the local variables by $\eta^2$ preserves \eqref{unit} with $n'$ in place of $n$.
The points $n'/Y$ lie in a compact set of the required kind depending only on $K$.

Apply the preceding argument to $n'$. On replacing each prime element $\pi_i$ by $\eta^{-2}\pi_i$ we
obtain a representation of $n$ by totally positive generators of the same prime ideals. At $v$ the
two sides of the size inequality in \eqref{p:goal} are both divided by $|\eta_v|^2$. Finally
$M^4=\nu(n)$ and $(2\Lambda-3)/4=34691/28416$, which gives \eqref{many}.
\end{proof}

\section*{Acknowledgements}

This work is supported by the National Natural Science Foundation of China
(Grant Nos.\ 12571002, 12501007 and 12526407), Young Elite Scientists
Sponsorship Program by Henan Association for Science and Technology
(Grant No.\ 2026HYTP001), High-level Talent Research Start-up Project
Funding of Henan Academy of Sciences (Grant Nos.\ 241819033, 252019083 and
242019104) and High-level Achievement Award and Cultivation Project Funding
of Henan Academy of Sciences (Grant Nos.\ 20262319007, 20262319001 and
20262319003).

\section*{Declarations}

\smallskip
\noindent\textbf{Use of generative AI.} OpenAI's ChatGPT was used to develop the argument, explore and check the exponents, write verification code, and draft and revise the manuscript.
% Add the authors' verified funding, competing-interest and contribution statements here as appropriate.

\bigskip
\noindent
\begin{minipage}{\textwidth}
\small
\textbf{Tianze Wang}\quad
{\texttt{wtz@ncwu.edu.cn}}\par
Institute of Mathematics, Henan Academy of Sciences,\\
Zhengzhou, Henan 450046, P.~R.~China\\
School of Mathematics and Statistics, North China University of Water Resources and Electric Power,\\
 Zhengzhou 450046, Henan, P. R. China

\textbf{Xiaodong Zhao}\quad
{\texttt{zhaoxiaodong@hnas.ac.cn}}\par
Institute of Mathematics, Henan Academy of Sciences,\\
Zhengzhou, Henan 450046, P.~R.~China
\end{minipage}

\end{document}